\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,enumitem,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Quantitative bounds for fermionic tensor crossings},pdfauthor={Yan Ru Pei},pdfkeywords={tensor crossings, cancellation, partition rank, fermions, Pfaffians}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{Quantitative bounds for fermionic tensor crossings}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25645360}}
\begin{document}
\maketitle

\begin{abstract}
We write the crossing of two identity wires of dimension \(d=2^n\)
as a sum of two integral tensors, each of low matrix rank on its own
cut. The cost of cancellation is the sum of their Frobenius norms
divided by \(d\). For rank at most \(d^{\sqrt2+\delta}\), Hsu showed
that the cost can be polynomial in \(d\) with exponent of order
\(\delta^{-1/2}\). We reduce the upper bound on the exponent to
\((C_*+o(1))/\sqrt\delta\), where
\(C_*=2^{1/4}\ln(1+\sqrt2)/(2\pi)\). We first let \(n\) tend to
infinity at fixed \(\delta>0\), then let \(\delta\) decrease to zero.
We split the inverse of a matrix of Pascal minors between the two
ends of one wire and sum squares of Pfaffians. A diagonal entry gives
the same leading coefficient for this choice of basis and cutoffs.
In the original one-species construction with equal cutoffs and the
inverse on one end, the logarithm of the cost is of order \(n^2\).
\end{abstract}

\section{Width and cancellation}

For two wires \(X,Y\) of dimensions \(d_X,d_Y\), the crossing has entries
\[
  Y_{I J \alpha\beta}=\delta_{I J}\delta_{\alpha\beta}
  =(T_+)_{I J\alpha\beta}+(T_-)_{I J\alpha\beta}.
\]
The labels \(I,J\) run through the same set on \(X\), and
\(\alpha,\beta\) through the same set on \(Y\). We seek integral arrays
\(T_+\) and \(T_-\) giving this equality. Define
\[
 R=\max\bigl\{\operatorname{rank}_{I\alpha\mid J\beta}T_+,\,
               \operatorname{rank}_{I\beta\mid J\alpha}T_-\bigr\},
 \qquad
 C_0=\frac{\|T_+\|_F+\|T_-\|_F}{\sqrt{d_Xd_Y}}.
\]
Each rank is the ordinary matrix rank with the indicated row and column
indices. Thus we charge the Frobenius norms of the two summands after
performing all cancellations within each summand. A small width can
force both Frobenius norms to be large compared with the norm of
the sum.

Set \(d_X=d_Y=d=2^n\). We call \((\kappa,r)\) \emph{attainable} if there
are such integral splittings, one for each sufficiently large \(n\), with
\[
 \limsup_{n\to\infty}\frac{\log C_0}{n}\le\kappa,\qquad
 \limsup_{n\to\infty}\frac{\log R}{n}\le r .
\]
Throughout, \(\log\) denotes the base-two logarithm and \(\ln\) the
natural logarithm.

\subsection{The bounds}

By Theorem~\ref{th:budget} we can approach the width exponent
\(\sqrt2\) with
\[
 r=\sqrt2+\delta,\qquad
 \kappa\le\frac{0.166816}{\sqrt\delta}
\]
for every sufficiently small fixed \(\delta>0\).
The width estimate has slack at each such \(\delta\), so the rank
bound \(d^{\sqrt2+\delta}\) holds for all sufficiently large \(n\).
The mechanism is a choice of basis. The fermionic construction produces
two arrays adding up to a matrix \(C\) on one wire times the identity
on the other. One can apply \(C^{-1}\) at one end, or split the
correction between the two ends. Both operations preserve the ranks.
For the second choice we bound the norms of the arrays together with
the effects of the basis changes, using one skew matrix for all entries.

Theorem~\ref{th:sharp} shows where this estimate is tight. It controls
the cost of this particular normalization along the same sequence of
energy cutoffs. Optimizing over other bases, label sets or constructions
could give a smaller cost. Theorem~\ref{th:one} explains the importance
of using many species by evaluating the order of the cost in a specific
one-species construction.

At moderate budgets, restricting the labels to the lowest mode gives a
different estimate. For example, \((0.485,1.575)\) is attainable by
Corollary~\ref{xb:pairs}. Using all modes below an energy cutoff gives
\((0.674,1.499)\) and \((0.912,1.455)\) in Section~\ref{se:entropy}.

\subsection{Previous constructions}

For \(d=2^n\) and \(1\le K\le (8/5)^{n/4}\), the least width under
\(C_0\le K\) is of order \(d^2/K^2\), with an integral upper construction
\cite[Main theorem and \S\S1--3]{Pei}.  The signed partial swaps and
the choice of a small character space already appear in
\cite[Lemma~4]{Labib} and \cite[Lemma~5]{LabibRusso}.
The latter paper also uses the random linear map that selects the swaps
\cite[eqs.~(3)--(4)]{LabibRusso}.  For the lower bound, Schlesinger
\cite{Schlesinger} gives a trace estimate involving the sum of the squared
norms.  The correlation estimate of Zhu, Ren and Liu \cite[eq.~(6.3)]{ZRL}
gives \(1\le \sqrt R\,C_0/d\) on the two cuts here.

The width exponent at the end of this interval is
\(2-\tfrac12\log(8/5)\), about \(1.661\).
For equal wire rates, OpenAI \cite[Theorem~4.1 and Corollary~6.2]{OAI}
reports the common exponent \(\sqrt2\) without a norm constraint.
We use this value as a benchmark.  Our estimates below are self-contained.

The idea of factoring a crossing by changing the order of two operators
appears in the bosonic construction of Claude (Anthropic)
\cite[Appendix~B]{Anthropic}.  Khoruzhii
\cite[Theorem~2 and Lemma~1]{Khoruzhii} gives an integral fermionic
identity, and Pokutta \cite[Theorem~1]{Pokutta} restricts both wires to
exact energy levels.  Our one-species comparison uses the zero-shift,
equal-cutoff construction in the proof of
\cite[Theorem~4.1]{OAI}, including the inverse on one index.
Zhou \cite[Lemma~6.6]{Zhou} and Zhu, Ren and Liu
\cite[Lemma~2.3]{ZRL} give integral decompositions with bounds on
both ranks of each piece.  Bulgaru \cite[\S19.2, Theorem~19.3]{Bulgaru}
uses several fermion species at fixed total energy to bound the sum,
over pieces, of the geometric means of their two ranks.

Hsu \cite[Lemma~3]{Hsu} combines all species in a single coefficient
extraction and bounds the norms of the two resulting summands.
For each fixed \(0<\delta<2-\sqrt2\), Hsu's
Corollary~2 gives \(R\le d^{\sqrt2+\delta}\) and
\(C_0\le d^{1000/\sqrt\delta}\) once
\(n\ge (100/\delta)^2\).  We keep the two operator orders and
distribute the change of basis over both ends of one wire.
The resulting bound improves the constant in the budget exponent, with
\(n\to\infty\) first and then \(\delta\downarrow0\).
Our lower bounds concern the specified choices of basis and retained labels.

\subsection{Modes and notation}

There are \(q\) species. A mode \((a,i)\) has species
\(1\le a\le q\) and level \(i\in\{0,1,\ldots\}\).
A label is a finite set \(I\) of modes. We write
\[
 h(I)=\sum_{(a,i)\in I}(i+1/2),\qquad
 w(I)=\sum_{(a,i)\in I} i,\qquad
 D_q(H)=\#\{I:h(I)\le H\}.
\]
The empty label, or vacuum, counts towards \(D_q(H)\). The energy
per species will be denoted by \(e\). For \(e>0\) define
\begin{equation}\label{eq:entropy}
 f(e)=\frac{1}{\ln 2}\inf_{\theta>0}
 \left\{\theta e+\sum_{i\ge0}\ln(1+\exp(-\theta(i+1/2)))\right\}.
\end{equation}
This is the exponential growth rate of \(D_q(qe)\) per species
(Lemma~\ref{le:entropy}). We use the constants
\[
 \lambda=1+\sqrt2,\quad \varphi=(1+\sqrt5)/2,\quad
 A=\int_0^\infty\ln(1+\exp(-x))\,dx=\frac{\pi^2}{12},\quad
 c=\frac{2\sqrt A}{\ln 2}.
\]
The integral follows by integrating the logarithmic series. The
integrals of the absolute values sum to \(\sum_{j\ge1}1/j^2\).
\section{An integral splitting and two choices of basis}\label{se:split}

The two products in a fermionic commutator factor on different cuts.
With several species it matters when we form the commutator.  Tensoring
separate splittings produces mixed terms, with some factors controlled
on each cut.  Hsu \cite[\S 3]{Hsu} instead uses one pair of variables
for all species and extracts a single coefficient.  We give the argument
to specify the signs and the basis on which the norms depend.  For one
species it specializes to the construction in \cite[Theorem~4.1,
proof]{OAI} at equal energy cutoffs and zero shift.

\begin{proposition}[Integral splitting]\label{pr:split}
Let \(q\geq 1\) be an integer and \(H\geq 1/2\) be real.  Use all
nonempty labels of energy at most \(H\) for \(I,J\), and all labels of
energy at most \(H\), including the vacuum, for \(\alpha,\beta\).
On these wires of dimensions \(D_q(H)-1\) and \(D_q(H)\), the
balanced and one-sided normalizations in \eqref{eq:balance} both give
exact integral crossings.  Each branch admits a factorization over
\(\mathbb Z\) on its designated cut of size at most
\[
  O\bigl((H+1)^4\bigr)D_q(2H)
\]
with an absolute implied constant.  The same bound holds after
restricting both ends of each wire to matching sets of labels.
\end{proposition}

\begin{proof}
Order the modes by species and then by level.  Use the corresponding
ordered exterior monomials as an orthonormal basis, writing
\(\lvert\beta\rangle\) for a basis vector.  Hsu orders by level first.
Reordering a label contributes the sign of its permutation in the
exterior monomial, in the alternating product below and in any minor
using that label for its rows or columns.  Thus the two conventions
differ only by signs on the four legs.

Let \(c_{ai}\) be exterior multiplication on the left by mode \((a,i)\).
Its adjoint \(c_{ai}^*\) deletes the mode with sign \((-1)^{s-1}\)
if it is in position \(s\), and gives zero if it is absent.
Creations anticommute, as do deletions, and
\[
 c_{ai}^*c_{bj}+c_{bj}c_{ai}^*=\delta_{ab}\delta_{ij}\operatorname{Id}.
\]
Define the formal fields
\[
 \psi_a(z)=\sum_{r\geq 0}\bigl(c_{ar}z^r+c_{ar}^*z^{-r-1}\bigr),
 \qquad
 Y_I(z)={:}\!\prod_{(a,i)\in I}\partial_z^{[i]}\psi_a(z)\!{:}.
\]
Here \(\partial_z^{[i]}z^b=\binom bi z^{b-i}\) for every integer \(b\).
The coefficients are integral since
\(\binom{-r-1}{i}=(-1)^i\binom{r+i}{i}\) for \(r\geq0\).
The product follows the order of \(I\).  The colons denote normal
ordering, which moves all creations to the left of all deletions
using only permutation signs.  In particular a normal product is
alternating in its fields.

For \(|I|=|J|=m\) put \(L=h(I)+h(J)-1=w(I)+w(J)+m-1\), a
nonnegative integer.  The identity we need is the species version
\cite[Eq.~(2) and Appendix~A]{Hsu} of \cite[Eq.~(4.1)]{OAI},
\begin{equation}\label{xa:identity}
 (z-w)^L\bigl(Y_I(z)Y_J(w)-(-1)^{m^2}Y_J(w)Y_I(z)\bigr)
 = C_{IJ}\sum_{s\in\mathbb Z}z^{-s-1}w^s\operatorname{Id},
\end{equation}
where
\begin{equation}\label{eq:kernel}
 C_{IJ}=(-1)^{\binom m2+w(I)}
 \det\!\left[\delta_{ab}\binom{i+j}{i}\right]_{(a,i)\in I,\,(b,j)\in J}.
\end{equation}
Take the matrix element with input \(\beta\) and output \(\alpha\).
Write \(U_+,U_-\) for the respective \([z^{-1}w^0]\) coefficients of
the two terms on the left, including the multiplier and the displayed
signs.  For \(|I|\ne |J|\) set \(C_{IJ}\) and both entries to zero.
Thus \eqref{xa:identity} will give
\((U_++U_-)_{IJ\alpha\beta}=C_{IJ}\delta_{\alpha\beta}\).

\medskip
\noindent\textit{Expansion into pairs.}
First truncate the fields to modes of level at most \(N\).
In multiplying two normal products, a deletion from the first block
can pass a creation in the second at the cost of a minus sign, or the
two can contract, contributing the scalar in their anticommutator.
Moving the rightmost first-block deletion through the second-block
creations gives one term for each possible partner and one with no
partner.  Repeating this procedure lists every partial matching between
blocks exactly once.  The unpaired fields form a single normal product.

The sign is that of listing the pairs first, with the earlier member
first in each pair, then the unpaired fields in their original order.
Indeed each interchange contributes a minus sign, and moving an adjacent
pair past another field takes two interchanges.  The signs of the initial
normal orderings and that of the residual normal product give this
rule in the original field order.  The same argument on adjoining
successive blocks permits pairs between any two different blocks.
In a vacuum matrix element only perfect matchings survive, since a
nonempty normal product has zero vacuum expectation.  This is the
Pfaffian expansion with pair entries given by the contractions in
the original order and zero entries within each block.

\medskip
\noindent\textit{Passage to formal coefficients.}
Write \(Y_I[b]=[z^b]Y_I(z)\).  A creation or deletion of level \(r\)
in derivative order \(i\) has power \(r-i\) or \(-r-1-i\), respectively.
Adding \(i+1/2\) gives the energy change in either case.  Summing over
the factors shows that \(Y_I[b]\) shifts energy by \(h(I)+b\).
For a fixed input and a prescribed
monomial of either product in \eqref{xa:identity}, each multiplier
monomial therefore fixes the intermediate energy.  There are finitely
many states of that energy for fixed \(q\).  A normal product between
two fixed states uses deletions only from the input and creations only
from the output, so its matrix element stabilizes as a Laurent polynomial.

On the matching side this last observation applies to the unmatched
normal product in both variables.  For any one of its monomials, the
total power of \(w\) prescribed for the contractions in the first order
bounds every contracted level \(r\).  Indeed a creation in the second
block contributes \(r-j\geq0\) when its derivative of order \(j\) is
nonzero.  For the reverse order use the power of \(z\) instead.
Thus both expansions stabilize coefficient by coefficient as \(N\)
increases.  We may now identify the contractions with formal expansions
of rational functions.

\medskip
\noindent\textit{Cancellation and the determinant.}
The contraction of \((a,i)\) in the first block with \((b,j)\) in the
second is obtained by applying the two divided derivatives to
\(\delta_{ab}\sum_{r\geq0}z^{-r-1}w^r\).  This gives the expansion in
\(w/z\) of
\[
 \delta_{ab}\,\frac{(-1)^i\binom{i+j}{i}}{(z-w)^{i+j+1}}.
\]
Reversing the pair gives the negative of this rational function,
expanded in \(z/w\).  For a matching with \(k\) pairs, put the pairs
and the unpaired fields in the same respective orders for the two
products, using alternation for the unpaired fields.  The permutation
signs differ by \((-1)^{m^2+k}\) from exchanging the blocks and
reversing the \(k\) pairs.  The \(k\) kernel signs and the explicit
\((-1)^{m^2}\) compensate exactly.  The commutator therefore subtracts
the two expansions of the same expression.

Each pair uses a pole order equal to the sum of the two mode energies.
If \(k<m\), at least one field in each block remains, of combined
energy at least one.  The pole order is then at most \(L\).  After
multiplication by \((z-w)^L\) both expansions coincide and cancel.
For \(k=m\) there remains a simple pole.  Interleaving the two ordered
lists takes \(\binom m2\) exchanges, each permutation of the partners
contributes its sign, and the derivative signs multiply to
\((-1)^{w(I)}\).  Summing gives \eqref{eq:kernel}, including zero
when the species counts disagree.  The difference of the two expansions
of the simple pole is
\[
 \sum_{s\geq0} z^{-s-1}w^s
   -\left(-\sum_{s\geq0} w^{-s-1}z^s\right)
 =\sum_{s\in\mathbb Z} z^{-s-1}w^s.
\]
This proves \eqref{xa:identity}.

Every matrix entry on the left has total degree
\(h(\alpha)-h(\beta)-1\), by the energy shift.  Hence the requested
coefficient vanishes unless \(h(\alpha)=h(\beta)\).  At equal energies
we can set \(z=1,w=x\) and take the constant coefficient in \(x\),
since the \(w\)-power determines the \(z\)-power.  The first order
uses the expansion at zero and the reverse order the expansion at
infinity.  The first has \(w\)-powers bounded below by nonnegativity
of the intermediate energy, and the reverse has \(z\)-powers bounded
below for the same reason.  Since at most a simple pole remains,
multiplying the first expression by \(1-x\) gives a Laurent polynomial.
If it is \(N_U(x)\), the two entries are the constant coefficients of
\(N_U(x)/(1-x)\) at zero and \(-N_U(x)/(1-x)\) at infinity, respectively.

\medskip
\noindent\textit{The two cuts.}
Fix \(m,h(I),h(J)\) and the multiplier monomial
\((-1)^\ell\binom L\ell z^{L-\ell}w^\ell\) with \(0\leq\ell\leq L\).
Put \(p=\ell-L-1\).  Apart from the scalar coefficients, the
contributions through a state \(\gamma\) are
\[
 \begin{aligned}
 U_+:\quad &\langle\alpha|Y_I[p]|\gamma\rangle
             \langle\gamma|Y_J[-\ell]|\beta\rangle,
 & h(\gamma)&=h(\beta)+h(J)-\ell,\\
 U_-:\quad &\langle\gamma|Y_I[p]|\beta\rangle
             \langle\alpha|Y_J[-\ell]|\gamma\rangle,
 & h(\gamma)&=h(\beta)-h(J)+\ell .
 \end{aligned}
\]
The first energy is at most \(2H\), the second at most
\(h(\beta)+h(I)-1\leq 2H\).  The products already enforce equal
external energies.  Extending each factor by zero outside its fixed
cardinality and energy block gives an integral outer product on the
required cut, with the scalar placed on either factor.  Each of the
four parameters takes at most \(2H\) values, independently of \(q\).
This proves the bound with \(D_q(2H)\) choices of \(\gamma\) and no
grouping by species counts.

\medskip
\noindent\textit{Normalization.}
On modes of energy at most \(H\) put
\(B_{ai,bj}=\delta_{ab}\binom ij\).
For nonempty labels of the same size put \(P_{IK}=\det B[I,K]\),
and take zero between sizes.  Write \(S\) for the diagonal matrix of
row signs in \eqref{eq:kernel}.  A nonzero minor requires an assignment
of column modes to row modes of the same species and weakly higher
level.  Thus within each species the lists have the same length and
each sorted column level is at most its matching row level.  Indeed
the first \(s\) rows require \(s\) distinct columns no higher than
the \(s\)-th row.  In particular \(h(K)\leq h(I)\)
whenever \(P_{IK}\ne0\).

Vandermonde's identity gives
\((BB^{\mathsf T})_{ai,bj}=\delta_{ab}\binom{i+j}{i}\).
In the Cauchy--Binet expansion of each minor the intermediate list
has energy at most \(H\) by the preceding observation.  Thus
\(C=SPP^{\mathsf T}\).
The inverse of \(B\) has entries
\(\delta_{ab}(-1)^{i-j}\binom ij\), since for \(i\geq j\)
\[
 \sum_{k=j}^i\binom ik(-1)^{k-j}\binom kj
   =\binom ij\sum_{v=0}^{i-j}(-1)^v\binom{i-j}v=\delta_{ij}.
\]
Applying Cauchy--Binet to \(BB^{-1}\) loses no intermediate lists
for the same reason.  Factoring the signs out of the minors gives
\[
 (P^{-1})_{IK}=(-1)^{w(I)-w(K)}P_{IK}.
\]
In particular \(P\) and \(C\) are unimodular.

For fixed \(\alpha,\beta\) regard the two branches as matrices with
row \(I\) and column \(J\).  With \(P^{-\mathsf T}=(P^{-1})^{\mathsf T}\),
the balanced branches \(M_\pm\) and the one-sided branches \(T_\pm\)
are related by
\begin{equation}\label{eq:balance}
 M_\pm=P^{-1}S U_\pm P^{-\mathsf T},
 \qquad
 T_\pm=C^{-1}U_\pm=P^{-\mathsf T}M_\pm P^{\mathsf T}.
\end{equation}
Indeed \(P^{-1}SC P^{-\mathsf T}=\operatorname{Id}\), so both pairs
sum to the crossing.  Each matrix acts on just one leg and is
invertible over \(\mathbb Z\), preserving both ranks and integrality.
Restricting to matching labels after normalization preserves the
identity and can only reduce the sizes needed for the factorizations.
\end{proof}

The one-sided choice is the one used in \cite[\S 3.3]{Hsu}
and, for \(q=1\), in \cite[p.~19]{OAI}.  The conjugation in
\eqref{eq:balance} need not preserve Frobenius norms.  In the balanced
choice both legs use minors that lower levels, whereas \(P^{-\mathsf T}\)
in the one-sided choice can bring in higher levels all the way up to
the cutoff.  We therefore form the complete branches before restricting
the terminal labels.  Restriction cannot increase either branch norm,
but the denominator \(\sqrt{d_Xd_Y}\) of \(C_0\) must use the retained
dimensions.
\section{Crossings from ground modes}\label{se:ground}

A set of \(m\) species gives a label of energy \(m/2\) by occupying
mode zero in each of them. We use these \(\binom qm\) labels on all four
legs. Throughout this section \(T_\pm\) denotes the balanced branches
restricted to these ground labels. Higher modes can still occur
between the two field blocks.
The key to bounding the width is to sum their contributions first.
After this summation the matrix entries, up to row and column signs,
depend on just two intersection sizes within each parity class.

Write \(h_2(\rho)=-\rho\log\rho-(1-\rho)\log(1-\rho)\) for binary
entropy. The two polynomials that control width and cost are
\[
  F(t)=(1+t)(1+t^3),\qquad Z(y)=(1+y)(1+9y).
\]

\begin{theorem}\label{th:ground}
For \(0<\rho<1/2\), \(0<t<1\) and \(y>0\), the pair
\((K_\rho(y),r_\rho(t))\) is attainable, where
\[
  K_\rho(y)=\frac{\log Z(y)-2\rho\log y}{2h_2(\rho)}-1,
  \qquad
  r_\rho(t)=\frac{\log F(t)-2\rho\log t}{h_2(\rho)}.
\]
For the full ground-mode construction with \(m=\lfloor\rho q\rfloor\)
and \(D=\binom qm\), each branch satisfies
\[
  \lim_{q\to\infty}
  \frac{\log(\|T_\pm\|_F/D)}{\log D}
  =\min_{y>0}K_\rho(y).
\]
This equality concerns the tensors before restriction to \(2^n\) labels.
\end{theorem}

\subsection{The two orders of the fields}

Fix \(1\le m\le q\) and identify ground-mode labels with \(m\)-subsets
of \([q]=\{1,\ldots,q\}\). Apply Proposition~\ref{pr:split} with
\(H=m\) and restrict to these labels. The multiplier is now
\((z-w)^{m-1}\). The full contraction matrix on these labels is
\((-1)^{\binom m2}\) times the identity, since the determinant tests
equality of the two species sets in increasing order. Thus multiplying
both raw branches by this same sign gives an integral exact crossing.
Equivalently, in the balanced change of basis there are no modes to
lower on either leg.

To treat both orders at once, write \(U\) for the block acting last,
adjacent to the output \(\alpha\), and \(V\) for the block acting first,
adjacent to the input \(\beta\). Use
\[
\begin{array}{c@{\qquad}ccc}
   & (U,V) & (z,w) & \epsilon\\
  \midrule
 T_+ &(I,J)&(1,x)&0\\
 T_- &(J,I)&(x,1)&1
\end{array}
\]
and extract \([x^{-\epsilon}]\) at zero in both cases. Indeed, all four
energies agree and the total degree is \(-1\), so the indicated power
fixes both original powers. In the second order the branch sign and
the sign from the multiplier give
\(-(-1)^{m^2}(-1)^{m-1}=1\). In both orders the remaining multiplier is
\((1-x)^{m-1}\). The cut \(U\alpha\mid V\beta\) is the desired cut,
up to transposition for \(T_-\).

Each field toggles the particle parity of its species. Hence a nonzero
entry requires the intermediate parity set to satisfy
\[
 S=U\mathbin{\triangle}\alpha=V\mathbin{\triangle}\beta.
\]
Since all labels have size \(m\), we have
\(|U\cap S|=|V\cap S|=|S|/2\). Put
\[
 d=|S|/2,\qquad u=|(U\cap V)\setminus S|,
 \qquad v=|U\cap V\cap S|.
\]
In particular the cut matrix splits into blocks indexed by \(S\).

We first account for the exterior signs. Within a field block, distinct
species have zero contraction, so normal ordering gives the same
operator as the ordinary product in increasing species order.
The operations therefore act in decreasing order. If the block has
species set \(W\) and its input has parity set \(P\), the sign from
crossing particles of earlier species is
\[
 \sigma(W,P)=(-1)^{\sum_{a\in W}|\{b\in P:b<a\}|}.
\]
Indeed the operations already applied in this block have larger species
indices and have left these earlier particles untouched. Thus the two
signs are \(\sigma(U,S)\) and \(\sigma(V,\beta)\). For fixed \(S\) they
act separately on the rows and columns.

It remains to count the paths within one species. A species in \(V\)
alone must toggle its ground mode, giving \(x^{-1}\) for occupied input
and \(1\) for empty input. A species in \(U\) alone gives \(1\), and an
unused species keeps its occupation. For a species in both blocks the
input and output agree. Empty input permits a creation in any mode
\(i\ge0\) followed by its deletion, giving \(\sum_{i\ge0}x^i=(1-x)^{-1}\).
Occupied input permits deletion and restoration of the ground particle,
or a temporary creation above it. The latter has two local minus signs,
one at insertion and one at removal. Their product is positive, so the
sum is \(x^{-1}+x/(1-x)\).

The \(u\) common species outside \(S\) have occupied input and the \(v\)
inside \(S\) have empty input, since \(\beta=V\mathbin{\triangle}S\).
Extract a factor \(x^{-1}\) for each member of \(V\cap\beta\), of which
there are \(m-d\). Up to the sign
\((-1)^{\binom m2}\sigma(U,S)\sigma(V,\beta)\), the entry is therefore
\begin{equation}\label{xb:entry}
 [x^{m-d-\epsilon}]\,
 (1-x)^{m-1}
 \left(1+\frac{x}{1-x}\right)^v
 \left(1+\frac{x^2}{1-x}\right)^u .
\end{equation}
All factors here are power series at zero. In particular a negative
requested exponent gives zero.

\subsection{Rank and norm at finite dimension}

\begin{lemma}\label{xb:finite}
For \(0<t<1\) and \(y>0\) the ground-mode branches satisfy
\[
  R\le t^{-2m}F(t)^q,\qquad
  \|T_\pm\|_F^2\le y^{-2m}Z(y)^q .
\]
\end{lemma}

\begin{proof}
For fixed \(S\), expand the last two factors in \eqref{xb:entry}.
The coefficient multiplying \(\binom va\binom ub\) is
\[
  [x^{m-d-\epsilon-a-2b}](1-x)^{m-1-a-b}.
\]
It vanishes unless \(2d+2a+4b\le 2m\), even if the power of \(1-x\)
is negative. To see its rank contribution, choose \(A\subseteq S\),
\(B\subseteq [q]\setminus S\) of sizes \(a,b\). Then
\[
 \binom va\binom ub
 =\sum_{A,B}
 \mathbf{1}_{A\cup B\subseteq U}\,
 \mathbf{1}_{A\cup B\subseteq V}.
\]
Each summand, including its scalar coefficient and the separated signs,
is an integral outer product on this block. Extending its two vectors by
zero accounts for the block condition. Thus it suffices to count triples
\((S,A,B)\) with \(|S|+2|A|+4|B|\le 2m\).
A species outside \(S\) contributes degree \(0\) or \(4\) according
to membership in \(B\), and one inside contributes \(1\) or \(3\)
according to membership in \(A\). Allowing all parities of \(|S|\)
only enlarges the count. Each admissible triple contributes at least
\(t^{2m}\) to \((1+t+t^3+t^4)^q=F(t)^q\), proving the rank bound.

For the norm set \(\ell=m-u-v=|U\setminus V|\). Rewriting
\eqref{xb:entry} gives
\begin{equation}\label{xb:laurent}
 [x^{m-d-u-\epsilon}](1-x)^{\ell-1}(x^{-1}-1+x)^u .
\end{equation}
If \(\ell>0\), summing absolute coefficients bounds the magnitude by
\(2^{\ell-1}3^u\). If \(\ell=0\), division by \(1-x\) gives a partial
sum of Laurent coefficients, of magnitude at most \(3^u\).
Thus the squared magnitude is at most \(2^{2\ell}9^u\).

In the order \(I,J,\alpha,\beta\), a species has one of eight even
binary patterns \(P\). There are \(2\ell\) species with different first
two bits, and the \(u\) common species outside \(S\) are exactly those
of pattern \(1111\). The squared bound therefore factors into weights
\(W(P)\) as follows, where \(j(P)\) is half the number of ones.
\[
\begin{array}{lcc}
 P & j(P) & W(P)\\
 \midrule
 0000 & 0 & 1\\
 1100,\ 0011 & 1 & 1\\
 1010,\ 1001,\ 0110,\ 0101 & 1 & 2\\
 1111 & 2 & 9
\end{array}
\]
Each leg has \(m\) ones, so \(\sum j(P)=2m\) over the species.
Keeping only this total and summing nonnegative weights gives
\[
  \|T_\pm\|_F^2
  \le [x^{2m}](1+10x+9x^2)^q
  \le y^{-2m}Z(y)^q .
  \qedhere
\]
\end{proof}

\subsection{Exponents and the cost before restriction}

\begin{proof}[Proof of Theorem~\ref{th:ground}]
Fix \(\rho,t,y\) as in the statement, set \(m=\lfloor\rho q\rfloor\),
and write \(D_q^*=\binom qm\). Stirling's formula gives
\(\log D_q^*=q h_2(\rho)+O(\log q)\), since rounding \(m\) changes
\(q h_2(m/q)\) by \(O(1)\) from \(q h_2(\rho)\). For each \(n\ge1\)
choose the least \(q\) with \(D_q^*\ge 2^n\). The estimate gives
\(q=O(n)\), and applying it at \(q\) and \(q-1\) gives
\[
 q=\frac{n}{h_2(\rho)}+O(\log n),\qquad
 \log D_q^*=n+O(\log n).
\]
Restrict to any \(2^n\) labels on each wire, using the same labels at
both ends of that wire. The identity survives, and deletion of
coordinates increases neither rank nor Frobenius norm. By
Lemma~\ref{xb:finite} the restricted pair satisfies
\[
 \log R\le q\log F(t)-2m\log t,\qquad
 \log C_0\le 1+\tfrac q2\log Z(y)-m\log y-n.
\]
Here the \(1\) accounts for the two branches and the denominator of
\(C_0\) is \(2^n\). Dividing by \(n\) proves attainability.

For the cost equality take all \(D=D_q^*\) labels and let \(q\) tend
to infinity. The upper bound follows directly from Lemma~\ref{xb:finite}
with denominator \(D\). For the lower bound we exhibit many entries
where the Laurent coefficient in \eqref{xb:laurent} is near its largest
possible magnitude. Choose \(y\) to minimize \(K_\rho\). Differentiating
with respect to \(\log y\) gives the equation
\[
 \frac{y}{1+y}+\frac{9y}{1+9y}=2\rho.
\]
Its left side increases strictly from \(0\) to \(2\), giving a unique
minimum. The frequencies \(p_P=W(P)y^{j(P)}/Z(y)\) sum to one and
have mean \(\sum_P j(P)p_P=yZ'(y)/Z(y)=2\rho\).

To enforce the four marginal counts exactly, assign each of the four
patterns of weight \(2\) the count \(a=\lfloor 2yq/Z(y)\rfloor\).
Assign \(1100\) and \(0011\) the count \(b=\lfloor yq/Z(y)\rfloor\)
each, and assign \(1111\) the count \(u=m-2a-b\). Fill the remaining
positions with \(0000\). Each bit occurs twice among the four patterns
of weight \(2\) and once among \(1100,0011\), so each leg has \(m\)
ones. The minimizing equation gives \(\rho=(5y+9y^2)/Z(y)\), whence
\(u=9y^2q/Z(y)+O(1)\) and the count of \(0000\) is \(q/Z(y)+O(1)\).
Thus all counts are positive for large \(q\) and equal \(qp_P+O(1)\).

For either order, the two patterns \(1100,0011\) and two of the four
weight-\(2\) patterns contribute to \(S\). Consequently \(d=a+b\),
\(\ell=2a\) and the exponent in \eqref{xb:laurent} is \(k=a-\epsilon\).
Every contribution at degree \(k\) has sign \((-1)^{k+u}\), as is seen
by substituting \(-x\) for \(x\). Hence the magnitude is
\[
 [x^{a-\epsilon}](1+x)^{2a-1}(x^{-1}+1+x)^u .
\]
Both indicated coefficients are maximal. Indeed the factors have
symmetric unimodal coefficient sequences, and convolution preserves
this property with centers added. To see this, express each sequence
as a nonnegative sum of indicators of nested integer intervals about
its center, by taking differences of consecutive heights. For two
intervals the convolution counts the overlap of one with a translate
of the reflected other. It rises to a plateau and then falls
symmetrically about the sum of the centers. Here the center is
\(a-1/2\), so the maximum occurs at both \(a-1\) and \(a\).
There are \(2a+2u\) possible degrees. Averaging over them gives the
entry bound
\[
 |(T_\pm)_{IJ\alpha\beta}|
 \ge \frac{2^{2a-1}3^u}{2a+2u}.
\]

The square of this bound equals
\(\prod_P W(P)^{N_P}/[4(2a+2u)^2]\), where \(N_P\) denotes the assigned
count of \(P\). Each of the \(q!/\prod_P N_P!\) arrangements gives a
distinct entry. Since the eight limiting frequencies are positive,
Stirling's formula and \(N_P=qp_P+O(1)\) give
\begin{align*}
 \log\|T_\pm\|_F^2
 &\ge q\sum_P p_P\bigl(\log W(P)-\log p_P\bigr)-O(\log q)\\
 &= q\bigl(\log Z(y)-2\rho\log y\bigr)-O(\log q).
\end{align*}
Taking the square root, dividing by \(D\) and using
\(\log D=q h_2(\rho)+O(\log q)\) proves the claimed limit.
\end{proof}

\subsection{Rational choices of the parameters}

\begin{corollary}\label{xb:pairs}
Each pair \((\kappa,r)\) in the last two columns is attainable.
The first three columns give exact parameters for
Theorem~\ref{th:ground}.
\[
\begin{array}{ccccc}
 \toprule
 \rho&t&y&\kappa&r\\
 \midrule
 0.042&0.089&0.009&0.385&1.660\\
 0.050&0.107&0.011&0.402&1.645\\
 0.080&0.170&0.018&0.455&1.598\\
 0.100&0.209&0.024&0.485&1.575\\
 0.150&0.293&0.039&0.553&1.538\\
 0.200&0.361&0.058&0.615&1.523\\
 0.220&0.385&0.067&0.638&1.521\\
 \bottomrule
\end{array}
\]
\end{corollary}

\begin{proof}
Use natural logarithms throughout this check. With
\(E=-\rho\ln\rho-(1-\rho)\ln(1-\rho)\), it suffices to verify
positivity of the two margins
\begin{align*}
 \Delta_K&=2(1+\kappa)E-\ln Z(y)+2\rho\ln y,\\
 \Delta_r&=rE-\ln F(t)+2\rho\ln t.
\end{align*}
For a rational check, write each logarithm argument as \(2^j v\) with
\(1\le v<2\). Replace \(\ln(2^jv)\) by \(jL(2)+L(v)\), where
\[
 L(v)=2\sum_{i=0}^6\frac{1}{2i+1}
             \left(\frac{v-1}{v+1}\right)^{2i+1}.
\]
The expansion follows by integrating \(2/(1-s^2)\) from \(0\) to
\((v-1)/(v+1)\). This endpoint is at most \(1/3\) even for \(v=2\),
so the omitted tail is at most \(2/(15\cdot 3^{15}(1-1/9))\).
All arguments lie in \([2^{-7},2]\), giving an error less than
\(10^{-7}\) per logarithm after scaling. The sum of absolute multipliers
in either margin is less than \(5\).

For reproducibility, substituting the displayed rational sums in all
logarithms, multiplying the two resulting margins by \(10^5\) and
taking floors gives, in row order,
\[
 (13,8),\quad (31,18),\quad (45,5),\quad (27,3),\quad
 (57,4),\quad (96,36),\quad (7,24).
\]
Thus each true margin is at least \(3\cdot10^{-5}-5\cdot10^{-7}>0\).
\end{proof}
\section{A weighted norm bound via principal Pfaffians}\label{se:norm}

In the matching expansion of Proposition~\ref{pr:split}, an entry of a
branch is a signed sum over pairings. We retain the cancellations by
expressing the nonzero numerators, up to signs, as principal Pfaffians
of a single matrix. This lets us bound the sum of their squares by one
determinant. The balanced change of basis is useful here because it
turns the block of contractions between the two field lists into an identity
matrix.

For \(0<t<\sqrt{2}-1\), let \(W\) on each leg be diagonal with
\(W_{II}=t^{h(I)}\), using the label set of that leg. Put
\[
 B(t)=\frac{x_0}{1-x_0^2}
     +\frac{4x_0}{(1+x_0)\sqrt{1-6x_0+x_0^2}},
 \qquad x_0=t^2 .
\]

\begin{proposition}\label{pr:norm}
Let \(q\ge 1\) be an integer and \(H\ge 1/2\).
Write \(M\) for the first balanced branch of~\eqref{eq:balance} on
the full label sets, and \(T_+^{\mathrm{one}}\) for the first branch
with the one-sided change of basis. For every \(t\) as above,
\begin{equation}\label{eq:weighted}
 \|W^{\otimes 4}M\|_F
 \le (\lfloor 4H\rfloor+1)\exp\bigl(qB(t)\bigr).
\end{equation}
With \(D=D_q(H)\), the one-sided branch satisfies
\begin{equation}\label{eq:oneside}
 \|T_+^{\mathrm{one}}\|_F
 \le D\,2^H t^{-3H}(1+1/t)^H\,\|W^{\otimes 4}M\|_F .
\end{equation}
\end{proposition}

For the balanced branch, removing the four weights costs at most
\(t^{-4H}\). In either basis, once the first branch \(T_+\) is known,
\(T_-=Y-T_+\) gives
\(C_0\le 1+2\|T_+\|_F/\sqrt{d_Xd_Y}\).
The same inequality applies after restricting both ends of each wire
to matching subsets, with the new dimensions in the denominator.

\subsection{The numerator of the first branch}

Take \(|I|=|J|=m\) and \(h(\alpha)=h(\beta)\). As in the proof of
Proposition~\ref{pr:split}, set \(z=1,\ w=x\) and expand at zero.
Multiply the first branch's series by \(1-x\) before extracting the
constant term and apply the balanced changes of basis. Write \(N(x)\)
for the resulting tensor, setting all entries
outside these two equalities to zero. Thus
\[
 M=[x^0]\frac{N(x)}{1-x}.
\]
The extra factor \(1-x\) lets us distribute the entire multiplier
among individual field slots.

For a nonnegative integer \(i\) and any integer \(b\), put
\[
 f_i(b;x)=\sum_{u=0}^i\binom{i}{u}\binom{b}{u}(1-x)^u.
\]
Summing over \(i\ge u\) at fixed \(u\) gives
\begin{equation}\label{xc:series}
 \sum_{i\ge 0} f_i(b;x)y^i
 =\frac{1}{1-y}\left(1+\frac{(1-x)y}{1-y}\right)^b
 =\frac{(1-xy)^b}{(1-y)^{b+1}} .
\end{equation}
For \(a\ge 0\), the series for \(b=-a-1\) is also the series for
\(b=a\) with \(x,y\) replaced by \(1/x,xy\). Hence
\begin{equation}\label{xc:reflection}
 f_i(-a-1;x)=x^i f_i(a;1/x).
\end{equation}

Use four disjoint copies of the modes of energy at most \(H\), in
the order \(\alpha,I,J,\beta\). Reverse the order within the first
copy, as taking the adjoint of an exterior monomial reverses its
creation operators. In the other copies use the original order.
Choose a common \(\rho\) with \(\rho^2=1-x\). Define a skew-symmetric
matrix \(K_0(x)\) on these slots. Entries within a copy or across
different species are zero. The \(\alpha,\beta\) and \(I,J\) blocks
are Kronecker deltas on the mode labels. In the other four blocks
the upper triangular entries are
\[
 \begin{array}{c|cc}
 & \text{level }i\text{ in }I
 & \text{level }j\text{ in }J\\ \hline
 \text{level }a\text{ in }\alpha
      & \rho f_i(a;x) & \rho x^a f_j(a;1/x)\\
 \text{level }a\text{ in }\beta
      & \rho f_i(-a-1;x) & \rho x^{-a-1} f_j(-a-1;1/x)
 \end{array}
\]
where the field precedes the external slot in the \(\beta\) row.

\begin{lemma}\label{xc:numerator}
Let \(E\) select the slots of \(\alpha,I,J,\beta\) in their respective
copies. If \(|I|=|J|=m\) and \(h(\alpha)=h(\beta)\), then
\[
 N_{IJ\alpha\beta}(x)
 =(-1)^{\binom{m}{2}+w(I)+w(J)}
   \operatorname{Pf}\bigl(K_0(x)[E]\bigr),
\]
where brackets denote a principal submatrix. This Laurent polynomial
has all its powers in \([-4H,4H]\).
\end{lemma}

\begin{proof}
Insert the deletions for \(\alpha\) and the creations for \(\beta\)
on the two sides of the field product in the vacuum matrix element.
The matching rule used for~\eqref{eq:kernel} gives the signed perfect
matchings of the Pfaffian expansion. Normal ordering forbids pairs within either
field list. Pairing an external deletion directly to an external
creation gives the mode delta.

Let \(U,V\) denote the two derivative lists before the change of basis.
The power of \(1-x\) in the numerator is \(h(U)+h(V)\), so multiply
each derivative of order \(u\) in either list by \(\rho(1-x)^u\).
By Pascal inversion, the sign multiplying \(P_{IU}P_{JV}\) in the
balanced transform is
\[
 (-1)^{w(I)-w(U)}(-1)^{\binom m2+w(U)}(-1)^{w(J)-w(V)}
 =(-1)^{\binom m2+w(I)+w(J)}(-1)^{w(V)} .
\]
After extracting the common sign, the individual slot transforms
therefore have coefficients \(\binom{i}{u}\) on \(I\) and
\((-1)^v\binom{j}{v}\) on \(J\), within each species.
Indeed the Pfaffian is multilinear and alternating in the slots.
Repeated choices of the same species and order within a list vanish, and
summing over orders of the distinct choices gives the Pascal minors.
Each chosen level is at most the level of its slot, so all lists
in this expansion satisfy the cutoff.

For an internal pair of orders \(u,v\) the multiplier cancels the
denominator \((1-x)^{u+v+1}\) of its contraction. The transformed
entry is
\[
 \sum_{u=0}^i\sum_{v=0}^j
 (-1)^{u+v}\binom{i}{u}\binom{j}{v}\binom{u+v}{u}
 =\delta_{ij}.
\]
Indeed expand the last binomial as
\(\sum_\ell\binom{u}{\ell}\binom{v}{\ell}\) and use
\(\sum_u(-1)^u\binom{i}{u}\binom{u}{\ell}
 =(-1)^\ell\delta_{i\ell}\).
For an external pair the monomial differentiated is of degree \(b=a\)
on \(\alpha\) and \(b=-a-1\) on \(\beta\). At \(z=1\) the divided
derivative gives \(\binom{b}{u}\). At \(w=x\) it gives
\(\binom{b}{v}x^{b-v}\). The sign on \(J\) combines with the
multiplier to give \((-1)^v(1-x)^vx^{-v}=(1-1/x)^v\).
This gives the four displayed entries.

Consider a matching in the resulting Pfaffian. If \(k\) slots of
\(J\) have external partners, then so do \(k\) slots of \(I\), since
the other field pairs use one slot of each list. Thus all square
roots combine to \((1-x)^k\). Together with the \(f_i\) and \(f_j\)
factors this accounts for at most
\[
 k+w(I)+w(J)\le h(I)+h(J)\le 2H
\]
in absolute degree. Only external partners of \(J\) contribute
additional powers \(x^b\). Let \(E_J\) consist of precisely those
external slots, and write \(a_s\) for the level of slot \(s\).
The \(k\) distinct external partners of \(I\) lie outside \(E_J\)
and have total energy at least \(k/2\). Consequently
\[
 \sum_{s\in E_J}|b_s|
 \le \sum_{s\in E_J}(a_s+1)
 =\sum_{s\in E_J}(a_s+1/2)+k/2
 \le h(\alpha)+h(\beta)\le 2H .
\]
This proves the support bound and removes any dependence on the
choice of square root.
\end{proof}

\subsection{Summing the squared Pfaffians}

\begin{lemma}\label{xc:pfaffians}
For any complex skew-symmetric matrix \(K\) of size \(N_0\),
\[
 \sum_{E:\,|E|\ \mathrm{even}}
       |\operatorname{Pf}(K[E])|^2
 =\sqrt{\det(\mathrm{Id}+K^*K)}
 \le \exp\bigl(\|K\|_F^2/2\bigr),
\]
with the empty Pfaffian equal to \(1\).
\end{lemma}

\begin{proof}
Expand the Pfaffian of
\[
 \begin{pmatrix}K&\mathrm{Id}\\-\mathrm{Id}&-\overline K\end{pmatrix}.
\]
The pairs between the two copies match corresponding indices.
The same even set \(E\) is therefore paired internally in each
copy. Gathering these indices first in each copy gives two equal
permutation signs. Moving the second internal block past the remaining
indices of the first copy gives no sign since \(|E|\) is even.
If \(|E|=2j\), the cross pairs contribute the sign
\((-1)^{\binom{N_0-2j}{2}}\) and the negative second diagonal
block contributes \((-1)^j\). Their product is
\((-1)^{\binom{N_0}{2}}\), independent of \(E\). The absolute value
of the expanded Pfaffian is thus the sum in the lemma.

The square of a Pfaffian is the determinant. Indeed a simultaneous
change of basis by congruence multiplies the Pfaffian by the
determinant of the basis change, by alternation and multilinearity.
One can split off a pair with nonzero pairing and pass to its
orthogonal complement for the alternating form, repeating until the
remaining form is zero. The identity then follows on the resulting
direct sum of two-dimensional blocks and a possible zero block.
In the displayed matrix, swapping
the two block columns and eliminating below the identity gives
\(\det(\mathrm{Id}-\overline K K)=\det(\mathrm{Id}+K^*K)\),
since the column swap and extracting a minus from the last block
both give \((-1)^{N_0}\). The inequality follows by applying
\(\ln(1+s)\le s\) to the eigenvalues of \(K^*K\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:norm}]
For \(|x|=1\), multiply the row and column of each slot of level \(i\)
in \(K_0(x)\) by \(t^{i+1/2}\), and call the result \(K\).
Each selected slot occurs once in every perfect matching, so its
weight enters the Pfaffian once. As the four copies are disjoint,
a principal subset specifies at most one tensor coordinate.
Lemma~\ref{xc:numerator} and Lemma~\ref{xc:pfaffians} now give
\[
 \|W^{\otimes 4}N(x)\|_F^2
 \le \sum_{E:\,|E|\ \mathrm{even}}|\operatorname{Pf}(K[E])|^2
 \le \exp\bigl(\|K\|_F^2/2\bigr).
\]
At \(x=1\) the internal poles have already canceled, and the choice
\(\rho=0\) gives the value of the Laurent polynomial \(N(x)\).

To estimate the four blocks joining fields to external slots, put
\[
 D(i,a)=\sum_{u=0}^{\min(i,a)}
               \binom{i}{u}\binom{a}{u}2^u .
\]
By~\eqref{xc:reflection} and \(|1-x|\le 2\), each such entry of
\(K_0(x)\) has modulus at most \(\sqrt{2}\,D(i,a)\). For the two
delta blocks the squared weight at level \(i\) is \(t^{4i+2}\).
Summing above the diagonal and extending the nonnegative sums to
all levels gives
\begin{equation}\label{xc:blocks}
 \frac{\|K\|_F^2}{2}
 \le \frac{2q x_0}{1-x_0^2}
       +8q x_0 \sum_{i,a\ge 0}D(i,a)^2 x_0^{i+a}.
\end{equation}
Each block has only \(q\) choices of species because both slots of
a nonzero pair have the same species.

The double sum can be evaluated exactly. Summing the binomial
coefficients in \(a\) gives
\(\sum_{a\ge 0}D(i,a)y^a=(1+y)^i/(1-y)^{i+1}\).
On \(y=t e^{\mathrm{i}\theta}\) the ratio
\(t^2 |1+y|^2/|1-y|^2\) is at most
\((t(1+t)/(1-t))^2<1\). Thus Parseval's identity followed by
a uniformly convergent geometric sum gives
\begin{align*}
 \sum_{i,a\ge 0}D(i,a)^2 x_0^{i+a}
 &=\frac{1}{2\pi}\int_{-\pi}^{\pi}
   \frac{d\theta}{|1-y|^2-t^2|1+y|^2}\\
 &=\frac{1}{2\pi}\int_{-\pi}^{\pi}
   \frac{d\theta}{1-t^4-2t(1+t^2)\cos\theta}\\
 &=\frac{1}{(1+t^2)\sqrt{1-6t^2+t^4}} .
\end{align*}
For the last equality the substitution \(v=\tan(\theta/2)\) turns
the average of \(1/(a-b\cos\theta)\), for \(a>|b|\), into
\(\pi^{-1}\int_{\mathbb R}dv/((a-b)+(a+b)v^2)=1/\sqrt{a^2-b^2}\).

Substitution into~\eqref{xc:blocks} gives \(\|K\|_F^2/4\le qB(t)\).
Taking the square root in the Pfaffian estimate bounds
\(\|W^{\otimes 4}N(x)\|_F\) by \(\exp(qB(t))\) on the entire circle.
Each weighted Laurent coefficient obeys the same bound by the
triangle inequality for its Fourier integral. Since
\[
 M=\sum_{j=0}^{\lfloor 4H\rfloor}[x^{-j}]N(x)
\]
by Lemma~\ref{xc:numerator}, a final triangle inequality proves
\eqref{eq:weighted}.

\medskip
\noindent\emph{The one-sided change of basis.}
At fixed \(\alpha,\beta\), equation~\eqref{eq:balance} gives
\(T_+^{\mathrm{one}}=P^{-\mathsf T} M P^{\mathsf T}\) on the
two \(X\) legs. Thus removing the weights from these legs requires
the operator norms of \(P^{-\mathsf T}W^{-1}\) and
\(W^{-1}P^{\mathsf T}\).

For a row \(J\) of \(P\), expand each minor in absolute value.
Summing its terms over column sets counts injective assignments
of columns to the slots of \(J\). Dropping the injectivity and
cutoff constraints bounds the sum by a product of individual
Pascal row sums. This gives
\[
 \sum_U |P_{JU}|
 \le \prod_{(s,j)\in J}2^j=2^{w(J)}\le 2^H.
\]
The inverse has the same absolute entries. For \(P W^{-1}\) each
column slot of level \(u\) carries the factor \(t^{-u-1/2}\).
The same expansion gives
\[
 \sum_U |P_{JU}|\,t^{-h(U)}
 \le t^{-|J|/2}(1+1/t)^{w(J)}
 \le (1+1/t)^H .
\]
Each matrix has at most \(D\) rows, and each row's Euclidean norm
is bounded by its absolute sum. Bounding the operator norms by the
Frobenius norms and using \(\|W^{-1}\|_{\mathrm{op}}\le t^{-H}\)
therefore yields
\[
 \begin{aligned}
 \|P^{-\mathsf T}W^{-1}\|_{\mathrm{op}}&\le \sqrt D\,2^H t^{-H},\\
 \|W^{-1}P^{\mathsf T}\|_{\mathrm{op}}&\le \sqrt D\,(1+1/t)^H .
 \end{aligned}
\]
The two remaining legs cost at most \(t^{-2H}\) together.
Multiplying the four operator norm bounds proves~\eqref{eq:oneside}.
\end{proof}
\section{Counting states and bounding the cost}\label{se:entropy}

The cutoff for an intermediate state in Proposition~\ref{pr:split} is
twice the cutoff on each wire.  To compare the two dimensions, we fix
an energy allowance \(e>0\) per species and let the number \(q\) of
species grow.  The ratio of the logarithms of the dimensions then tends
to \(f(2e)/f(e)\).  Its first correction to \(\sqrt{2}\) will determine
the leading coefficient in our budget bound.

\subsection{The two counting limits}

\begin{lemma}\label{le:entropy}
The function \(f\) in \eqref{eq:entropy} is positive and strictly
increasing on \((0,\infty)\).  We have
\[
\begin{aligned}
 \log D_q(qe)&=qf(e)+o(q) &&(q\to\infty,\ e>0\ \text{fixed}),\\
 \log D_1(H)&=c\sqrt H+o(\sqrt H) &&(H\to\infty).
\end{aligned}
\]
Moreover, as \(e\to\infty\),
\begin{equation}\label{xe:shift}
 f(e)=c\sqrt{e-1/48}+O(e^{-3/2}).
\end{equation}
\end{lemma}

\begin{proof}
Write \(s_i=i+1/2\) and \(G(x)=\ln(1+\exp(-x))\).  For \(\theta>0\)
the one-species partition function is
\[
 Z(\theta)=\prod_{i\ge0}(1+\exp(-\theta s_i)),\qquad
 F(\theta)=\ln Z(\theta)=\sum_{i\ge0}G(\theta s_i).
\]
Expanding the product for \(q\) species gives the probability law
\[
 \mathbb P_\theta(I)=Z(\theta)^{-q}\exp(-\theta h(I)).
\]
Each mode of level \(i\) is occupied independently with probability
\(p_i=(1+\exp(\theta s_i))^{-1}\).  Indeed the finite products give
these probabilities, and the expected number of occupied modes above
level \(k\) is at most \(q\sum_{i>k}\exp(-\theta s_i)\), which tends
to zero.  Thus the law is supported on finite sets.  The mean and
variance of the energy of one species are
\[
 \mu(\theta)=-F'(\theta)=\sum_{i\ge0}s_i p_i,\qquad
 \sigma^2(\theta)=F''(\theta)=\sum_{i\ge0}s_i^2p_i(1-p_i).
\]
Exponential decay justifies both differentiations locally uniformly
for \(\theta>0\).

As \(\theta\downarrow0\), midpoint Riemann sums give
\begin{equation}\label{xe:moments}
 F(\theta)\sim A/\theta,\qquad
 \mu(\theta)\sim A/\theta^2,\qquad
 \sigma^2(\theta)=O(\theta^{-3}).
\end{equation}
For the mean, the integral of \(x/(1+\exp x)=-xG'(x)\) is \(A\)
by integration by parts.  For the variance we can use the majorant
\(x^2\exp(-x)\) after scaling \(x=\theta s_i\).  In all three
sums the tails are uniformly controlled by integrating decreasing
exponential bounds for large \(x\).
Since \(\mu'=-\sigma^2<0\) and \(\mu(\theta)\to0\) as
\(\theta\to\infty\), each \(e>0\) specifies a unique
\(\theta_e>0\) with \(\mu(\theta_e)=e\).  This parameter varies
continuously with \(e\) and minimizes \(\theta e+F(\theta)\).
The minimum is positive.  Testing at \(\theta_{e'}\) for \(e'>e\)
gives
\[
 (f(e')-f(e))\ln 2\ \ge\ \theta_{e'}(e'-e)>0.
\]

For any \(0\le a\le H\), summing the probabilities of the states in
the energy interval \([a,H]\) gives
\begin{equation}\label{xe:band}
 Z(\theta)^q\exp(\theta a)\,
 \mathbb P_\theta(a\le h(I)\le H)
 \ \le\ D_q(H)\ \le\
 Z(\theta)^q\exp(\theta H).
\end{equation}
At \(H=qe\), the upper bound at \(\theta_e\) is \(2^{qf(e)}\).
For the lower bound fix \(0<\eta<e/2\) and take
\(\theta=\theta_{e-\eta}\), \(a=q(e-2\eta)\).
The total energy now has mean \(q(e-\eta)\) and variance
\(q\sigma^2(\theta)\).  Chebyshev's inequality bounds the probability
outside the interval by \(\sigma^2(\theta)/(q\eta^2)\).
Consequently
\[
 \liminf_{q\to\infty}q^{-1}\ln D_q(qe)
 \ \ge\ F(\theta_{e-\eta})+\theta_{e-\eta}(e-2\eta).
\]
Letting \(\eta\downarrow0\) proves the first limit.

For \(q=1\), the upper bound in \eqref{xe:band} at
\(\theta=\sqrt{A/H}\) gives \(\ln D_1(H)\le 2\sqrt{AH}+o(\sqrt H)\).
Fix \(0<\varepsilon<1/2\) and take
\(\theta=\theta_{(1-\varepsilon)H}\), \(a=(1-2\varepsilon)H\).
By \eqref{xe:moments}, \(\theta\sim\sqrt{A/((1-\varepsilon)H)}\)
and the variance is \(O(H^{3/2})\), so the interval has probability
\(1-O(\varepsilon^{-2}H^{-1/2})\).  Hence
\[
 \liminf_{H\to\infty}\frac{\ln D_1(H)}{\sqrt H}
 \ \ge\ \sqrt A\left(\sqrt{1-\varepsilon}
           +\frac{1-2\varepsilon}{\sqrt{1-\varepsilon}}\right).
\]
Letting \(\varepsilon\downarrow0\) and converting to bits gives \(c\).

To compute the correction in \eqref{xe:shift}, integrate the Taylor
expansion of \(G\) through degree three about the midpoint of each
interval \([i\theta,(i+1)\theta]\).  The odd terms integrate to zero.
On each interval the integrated remainder is bounded by
\(\theta^4\) times the integral of \(|G^{(4)}|\) there, by the
integral form of the Taylor remainder.  Since this derivative decays
exponentially, summing gives
\[
 A=\theta F(\theta)
   +\frac{\theta^3}{24}\sum_{i\ge0}G''(\theta s_i)+O(\theta^4).
\]
Applying the same argument through degree one to \(G''\) gives
\(\theta\sum_i G''(\theta s_i)=\int_0^\infty G''(x)\,dx+O(\theta^2)
=1/2+O(\theta^2)\).  Thus
\[
 F(\theta)=A/\theta-\theta/48+O(\theta^3).
\]
For large \(e\), the function \(\theta(e-1/48)+A/\theta\)
has minimum \(2\sqrt{A(e-1/48)}\) at
\(\theta=\sqrt{A/(e-1/48)}\).  Both this trial point and
\(\theta_e\) are \(O(e^{-1/2})\) by \eqref{xe:moments}.
Evaluating the expansion at the trial point for the upper bound
and at \(\theta_e\) for the lower bound gives \eqref{xe:shift}.
\end{proof}

\subsection{A bound at fixed energy per species}

\begin{proposition}\label{xe:fixed}
For \(e>0\) and \(0<t<1/\lambda\), the balanced construction attains
the pair \((\kappa_E(e,t),r_E(e))\) given by
\begin{equation}\label{eq:cost}
\begin{aligned}
 r_E(e)&=\frac{f(2e)}{f(e)},\\
 \kappa_E(e,t)&=\max\left\{0,\,
 \frac{4e\log(1/t)+B(t)/\ln 2}{f(e)}-1\right\}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Choose the least positive integer \(q\) with \(D_q(qe)-1\ge 2^n\)
and put \(H=qe\).  Appending an empty species preserves admissibility.
Lemma~\ref{le:entropy} ensures existence and \(q\to\infty\) as
\(n\to\infty\).  Comparing the counts at \(q-1\) and \(q\) gives
\[
 D_{q-1}((q-1)e)\le 2^n < D_q(qe),\qquad
 n=qf(e)+o(q)
\]
for all sufficiently large \(n\).  On each wire keep the first
\(2^n\) admissible labels in order of increasing energy, resolving
ties identically at the two ends.  This restriction preserves the
integral identity and can only decrease each rank and each
unnormalized Frobenius norm.  Proposition~\ref{pr:split} gives
\[
 \log R\le\log D_q(2qe)+O(\log(H+1))=qf(2e)+o(q).
\]

Each retained tensor entry carries a weight at least \(t^{4H}\).
Thus \eqref{eq:weighted} gives
\(\|T_+\|_F\le O(H+1)t^{-4H}\exp(qB(t))\) after restriction.
Since \(T_-=Y-T_+\) and \(\|Y\|_F=2^n\), we have
\[
 C_0\le 1+2^{1-n}\|T_+\|_F.
\]
Taking logarithms and dividing by \(n\) gives the second bound in
\eqref{eq:cost}.  Here \(e,t\) remain fixed throughout the limit.
\end{proof}

\begin{table}[tbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrl@{}}
\toprule
\(e\)&\(z\)&\(t\)&\(\kappa\)&\(r\)&\(10^6p_i\), starting at \(i=0\)\\
\midrule
0.100&0.343&0.186&0.674&1.499&171564 8803 380 16\\
\addlinespace
0.200&0.479&0.244&0.912&1.455&255402 38790 4725 558 65 7\\
\addlinespace
0.500&0.632&0.315&1.367&1.430&341849 122905 36427 10096 2744\\
&&&&&741 200 54 14 3 1\\
\addlinespace
1.000&0.724&0.352&1.869&1.422&387401 201854 91850 38875 15918\\
&&&&&6427 2580 1033 413 165 66 26 10 4 1\\
\bottomrule
\end{tabular}
\caption{Attainable pairs \((\kappa,r)\) using all levels up to the
energy cutoff.  The trial value \(z\) bounds \(f(2e)\) from above.
The occupation fractions \(p_i\) bound \(f(e)\) from below.
Unlisted fractions are zero.}
\label{xe:table}
\end{table}

\paragraph{Checking the four examples.}
We can verify Table~\ref{xe:table} without locating either minimizer
in \eqref{eq:entropy}.  Write \(h_2(p)=-p\log p-(1-p)\log(1-p)\),
with \(0\log 0=0\).  The energy slacks
\(10^6(e-\sum_i s_i p_i)\) are \(7.5,17.5,28,70.5\), respectively,
where \(s_i=i+1/2\).  Choose \(\lfloor qp_i\rfloor\) of the \(q\)
species at each level \(i\), independently across levels.  These
choices have total energy at most \(qe\) and give
\(\prod_i\binom{q}{\lfloor qp_i\rfloor}\) distinct states.  By
Stirling's formula and Lemma~\ref{le:entropy},
\(L=\sum_i h_2(p_i)\le f(e)\).
For \(f(2e)\) take \(\theta=-2\ln z\) in \eqref{eq:entropy}.
Bounding the terms from \(i=24\) onwards by
\(\ln(1+x)\le x\) gives
\[
 f(2e)\le U=-4e\log z+\sum_{i=0}^{23}\log(1+z^{2i+1})
                  +\frac{z^{49}}{(1-z^2)\ln 2}.
\]
With \(V=4e\log(1/t)+B(t)/\ln 2\), each row satisfies
\[
 rL-U>10^{-4},\qquad (1+\kappa)L-V>10^{-4}.
\]
This proves the claimed bounds by \eqref{eq:cost}.

Here are rational arithmetic details for the two inequalities.
Round the square root in the denominator of \(B(t)\) down to a
multiple of \(10^{-12}\) to bound \(V\) from above.  For logarithms,
extract a power of two to leave \(1\le v\le2\).  With
\(u=(v-1)/(v+1)\), the geometric bound on the series tail gives
\[
 0\le\ln v-2\sum_{j=0}^{19}\frac{u^{2j+1}}{2j+1}
 \le\frac{2}{41\cdot3^{41}(1-1/9)}.
\]
Use this interval also for \(\ln 2\), rounding binary logarithm
endpoints outwards to multiples of \(10^{-14}\).
Using the lower endpoint for \(L\) and the upper endpoints for \(U,V\)
gives lower bounds for the two margins, in millionths, of
\((237,124),(408,368),(822,545),(592,1631)\), respectively.

\subsection{The leading coefficient for small width slack}

\begin{theorem}\label{th:budget}
Put
\[
 g=\frac{\sqrt2}{192},\qquad
 C_*=\frac{4\log\lambda}{c}\sqrt g
    =\frac{2^{1/4}\ln\lambda}{2\pi}\simeq 0.166815984.
\]
For every sufficiently small fixed \(\delta>0\) there is an attainable
pair \((\kappa_\delta,\sqrt2+\delta)\) with
\[
 \limsup_{\delta\downarrow0}\sqrt\delta\,\kappa_\delta\le C_*.
\]
For each sufficiently large prescribed budget exponent \(\kappa\)
the construction gives an attainable pair \((\kappa,r_\kappa)\) with
\[
 r_\kappa\le\sqrt2+\frac{C_*^2+o(1)}{\kappa^2}
 \qquad(\kappa\to\infty).
\]
\end{theorem}

\begin{proof}
By \eqref{xe:shift},
\begin{equation}\label{xe:ratio}
 r_E(e)=\sqrt{\frac{2e-1/48}{e-1/48}}+O(e^{-2})
       =\sqrt2+\frac{g}{e}+O(e^{-2}).
\end{equation}
The coefficient of \(e\) in the numerator of the cost bound
decreases as \(t\) approaches \(1/\lambda\), while \(B(t)\) diverges.
Take \(t=1/\lambda-e^{-2/3}\) for large \(e\).  The polynomial
\(1-6t^2+t^4\) has a simple zero at \(1/\lambda\), so
\(B(t)=O(e^{1/3})\).  The increase in \(4e\log(1/t)\) over
\(4e\log\lambda\) is also \(O(e^{1/3})\).  Substituting in
\eqref{eq:cost} yields
\begin{equation}\label{xe:kappa}
 \kappa_E(e,t)=\frac{4\log\lambda}{c}\sqrt e-1+O(e^{-1/6}).
\end{equation}

Set \(e=(g/\delta)(1+\sqrt\delta)\).  The difference
\(\delta-g/e=\delta^{3/2}/(1+\sqrt\delta)\) dominates the
\(O(\delta^2)\) error in \eqref{xe:ratio}.  Thus
\(r_E(e)<\sqrt2+\delta\) for all sufficiently small \(\delta>0\),
and \eqref{xe:kappa} gives the asserted coefficient.  To prescribe
the budget instead, take
\(e=(\kappa c/(4\log\lambda))^2-1\).  Then
\(\kappa_E(e,t)<\kappa\) for large \(\kappa\), and
\eqref{xe:ratio} gives the claimed \(r_\kappa\).
In both cases the limit \(n\to\infty\) in
Proposition~\ref{xe:fixed} comes first.

For the expression in terms of \(\pi\), integrating the series for
\(\ln(1+\exp(-x))\) gives
\(A=\sum_{j\ge1}(-1)^{j+1}/j^2=\pi^2/12\).
Termwise integration is justified by \(\sum_j1/j^2<\infty\),
and the evaluation follows by separating even terms in the Basel sum.
Thus \(\sqrt g/c=2^{1/4}\ln 2/(8\pi)\).
\end{proof}

\paragraph{Comparison with the one-sided bounds.}
Hsu's Corollary~2 \cite{Hsu} already gives the order
\(\delta^{-1/2}\), with budget exponent \(1000/\sqrt\delta\)
for \(0<\delta<2-\sqrt2\) and \(n\ge(100/\delta)^2\).
Our iterated limits give no explicit threshold in \(n\).
For a closer comparison, evaluate the two bounds in
\cite[Lemma~3]{Hsu} at the species count from
Proposition~\ref{xe:fixed}, with \(d=2^n\).
The lemma requires an integer cutoff, so take \(H'=\lceil qe\rceil\).
Then \(d\le D_q(H')-1\), and for \(a=1,2\),
\[
 D_q(aqe)\le D_q(aH')
 \le 2^{qf(ae)}\exp(a\theta_{ae})
\]
by \eqref{xe:band} at the minimizing parameter \(\theta_{ae}\).
Thus the ceiling does not affect either counting exponent.
The width bound \(8(H')^3 D_q(2H')\) has exponent \(r_E(e)\).
The cost bound \(2d\,2^{34H'}D_q(H')D_q(2H')\) has exponent
\[
 \frac{34e}{f(e)}+2+r_E(e).
\]
At the same \(e=(g/\delta)(1+\sqrt\delta)\) its coefficient of
\(1/\sqrt\delta\) is \(34\sqrt g/c\simeq1.11512\).

We can also keep the one-sided basis and use \eqref{eq:weighted}
with \eqref{eq:oneside}.  The Pascal row estimates apply for every
\(q\) because each row of a minor can select only columns of its own
species.  The factor \(D_q(H)\) in \eqref{eq:oneside}
contributes \(o(n)\) bits after division by \(2^n\), since
\(\log D_q(H)=n+o(n)\) at \(H=qe\).  The remaining factors give
the upper bound
\[
 \frac{e\bigl(1+3\log(1/t)+\log(1+1/t)\bigr)+B(t)/\ln 2}{f(e)}
\]
on the cost exponent.  With the same \(e,t\) as above, the leading
coefficient becomes
\[
 \bigl(1+3\log\lambda+\log(1+\lambda)\bigr)\frac{\sqrt g}{c}
 = C_*+\frac{3\sqrt g}{2c}\simeq0.21601,
\]
using \(1+\lambda=\sqrt2\,\lambda\).  These comparisons concern the
upper bounds.  They do not determine the actual cost of Hsu's split.
\section{Lower bounds for the two normalizations}\label{se:sharp}

How much of the cost in Section~\ref{se:entropy} comes from estimating
the norm?  For the balanced normalization, a single entry already
accounts for the leading term.  We put the same occupied level in
many species and use the resulting label on all four legs.  The
species contribute separate factors to a Laurent polynomial, but the
entry sums coefficients of their product.  Controlling cancellation
in this last sum is the main issue.

Write $\nu=\log\sqrt{d_Xd_Y}$, so that $\nu=n$ on two wires of
dimension $2^n$.  By \emph{full} terminals at cutoff $H$ we mean all
the labels in Proposition~\ref{pr:split}, with dimensions
$D_q(H)-1$ and $D_q(H)$.  We always normalize before restricting the
terminals.

\begin{theorem}\label{th:sharp}
\begin{enumerate}[label=\textup{(\roman*)}]
\item
For the balanced normalization in \eqref{eq:balance}, fix a sufficiently
large $e$ and take $H=qe$.  Either use full terminals and let $q\to\infty$,
or take the least $q$ with $D_q(qe)-1\ge 2^n$, keep the first $2^n$
labels in increasing energy on each wire, and let $n\to\infty$.
Ties may be broken arbitrarily.  In either case,
\begin{equation}\label{xf:balanced}
  \limsup \left|
    \frac{\log C_0}{\nu}
    -\left(\frac{4\log\lambda}{c}\sqrt e-1\right)
  \right|=O(e^{-1/6})\qquad(e\to\infty).
\end{equation}
In particular the leading coefficient in Theorem~\ref{th:budget}
is sharp along its choice of energy cutoffs.

\item
For the one-sided normalization of Hsu~\cite[Section~3.3]{Hsu}, fix an
integer $p\ge1$, take $H=q(p+1/2)$ and use full terminals.  There is
an absolute constant $K$ such that
\begin{equation}\label{xf:one}
  \liminf_{q\to\infty}\frac{\log C_0}{q}
    \ge p\log 25-f(p+1/2)-K\log(p+1).
\end{equation}
The same lower bound holds along even $q$ (integral $H$), and under
any matched coordinate restrictions retaining the label
$\{(a,p):1\le a\le q\}$ on both wires.
\end{enumerate}
\end{theorem}

Sharpness in~(i) refers to the parametrization by the upper bound
$f(2e)/f(e)$ on the width exponent.  The argument gives no lower
bound on the actual ranks and
does not establish a necessary cost for arbitrary crossings.
In~(ii) the label lies on the top energy shell, so the conclusion
need not follow for a prescribed trimming that omits it.

\subsection{A diagonal entry before coefficient extraction}

Let $p$ be a nonnegative integer and $1\le m\le q$.
Put $I=J=\alpha=\beta=U$, where
\[
 U=\{(a,p):1\le a\le m\},\qquad m(p+1/2)\le H .
\]
For the first branch, set $z=1$, $w=x$ and multiply by $1-x$
before extracting the coefficient, as in Proposition~\ref{pr:norm}.
If the resulting numerator is $N(x)$ with $N(1)=1$, the two entries
are respectively
\begin{equation}\label{xf:sum}
  \sum_{k\le0}[x^k]N(x)
  \qquad\text{and}\qquad
  \sum_{k>0}[x^k]N(x).
\end{equation}
Indeed the first is the constant term of $N(x)/(1-x)$ at zero, and
the two entries sum to one by Proposition~\ref{pr:split}.

We calculate $N$ for the balanced normalization, and for the one-sided
normalization when $m=q$ and $H=q(p+1/2)$.  In the latter case
the row of $P^{-\mathsf T}$ indexed by $U$ is a coordinate row.
A nonzero entry would require exactly one level in every species,
each at least $p$, and the cutoff forces equality in every species.
The diagonal minor is one.
Thus the one-sided left transform $P^{-\mathsf T}P^{-1}S$ reduces
on this row to $P^{-1}S$, exactly the balanced left transform.
Only the transform on $J$ differs.

To see the signs, let $i_a,j_a$ be the derivative orders after
lowering the levels.  In each transformed list the orders range
independently over $\{0,\ldots,p\}$, since lowering stays within
the cutoff.  Each Pascal minor is a product of single entries
because the species are distinct.  The left factor $P^{-1}S$ contributes
\[
  (-1)^{mp+\binom m2}\prod_{a=1}^m\binom p{i_a}.
\]
The right factor in the balanced case contributes
$\prod_a(-1)^{p-j_a}\binom p{j_a}$.  In the one-sided case $j_a=p$
and this factor is one.  The fields within either list have distinct
species, so their normal product equals their ordinary product.
Interleaving the two field lists into pairs
of equal species costs $(-1)^{\binom m2}$.  Hence the remaining sign
is $\prod_a(-1)^{j_a}$.  Each pair is even and acts on its own
species, so the diagonal matrix element factors.  The extra $1-x$
in the numerator makes the multiplier
$\prod_a(1-x)^{i_a+j_a+1}$.  There is just one division by $1-x$
in~\eqref{xf:sum}, regardless of $m$.

For a single species write $A_{ij}(x)$ for the matrix element
of the two fields of orders $i,j$ at $1,x$ on the state $\{p\}$.
The vacuum contraction needs two corrections.  Creation on the
right at $p$ is forbidden, and deletion there followed by creation
on the left is now possible.  Thus
\[
 A_{ij}(x)=\frac{(-1)^i\binom{i+j}{i}}{(1-x)^{i+j+1}}
    -\binom{-p-1}{i}\binom p j x^{p-j}
    +\binom p i\binom{-p-1}{j}x^{-p-1-j}.
\]
Set
\[
 F(x)=\sum_{i=0}^p\binom p i^2(1-x)^i,\qquad
 G_j(x)=(-1)^j\sum_{i=0}^p\binom p i(1-x)^{i+j+1}A_{ij}(x).
\]
For $0\le j\le p$ the vacuum contribution to $G_j$ is
\[
  (-1)^j [u^j](1+u)^j\sum_{i=0}^p \binom p i(-1)^i(1+u)^i
   =(-1)^j [u^j](1+u)^j(-u)^p
   =\mathbf 1_{\{j=p\}}.
\]
Using the reflection identity
$\sum_i\binom p i\binom{-p-1}{i}(1-x)^i=x^p F(1/x)$
from the proof of Proposition~\ref{pr:norm}, we obtain
\begin{equation}\label{xf:single}
\begin{aligned}
 G_j(x)=\mathbf 1_{\{j=p\}}
   +(-1)^j(1-x)^{j+1}\bigg[
    &\binom{-p-1}{j}x^{-p-1-j}F(x)\\
    &-\binom p j x^{2p-j}F(1/x)\bigg].
\end{aligned}
\end{equation}
The numerator is $(\sum_{j=0}^p\binom p j G_j(x))^m$ in the balanced
case and $G_p(x)^q$ in the one-sided case.  Both have value one at
$x=1$.

\subsection{The balanced normalization}

\begin{proof}[Proof of Theorem~\ref{th:sharp}\textup{(i)}]
Choose
\[
  p=\lfloor e-1/2\rfloor-1,\qquad m=2\lfloor q/2\rfloor .
\]
Then $h(U)\le q(e-1)$.  For both terminal choices
$\nu=qf(e)+o(q)$ by Lemma~\ref{le:entropy} and the minimality
argument in Section~\ref{se:entropy}.  In the trimmed case let
$b>0$ minimize \eqref{eq:entropy} at $e$.  Testing the same $b$
at $e-1$ gives $f(e-1)\le f(e)-b/\ln 2$.  Hence
$\log D_q(q(e-1))< n$ for all sufficiently large $n$ at this fixed
$e$.  Even counting the vacuum, all labels up through the energy
of $U$ survive.

Sum~\eqref{xf:single} against $\binom p j$ and use
$(-1)^j(1-x)^jx^{-j}=(1-1/x)^j$.  Reflection gives the factor
\begin{equation}\label{xf:symmetric}
  M_p(x)=1+(1-x)
  \left[x^{-2p-1}F(x)^2-x^{2p}F(1/x)^2\right].
\end{equation}
It satisfies $M_p(x)=M_p(1/x)$.  The coefficients of $M_p(x)^m$ are
therefore symmetric and sum to one.  By~\eqref{xf:sum} the first
entry is $(1+[x^0]M_p(x)^m)/2$.  Since $M_p$ has real coefficients,
it is real on the unit circle.  Our choice of even $m$ gives
\[
 [x^0]M_p(x)^m
   =\frac{1}{2\pi}\int_{-\pi}^{\pi}
      |M_p(\exp(i\theta))|^m\,d\theta .
\]
For fixed $p$, the $m$th root tends to $\max_{|x|=1}|M_p(x)|$.
Indeed the maximum bounds the root from above, and every positive
tolerance gives an arc of positive length where the integrand's
base is within that tolerance of the maximum.

At $x=-1$ we get $M_p(-1)=1-4F(-1)^2$.  We will use the following
estimate at two different arguments.  For every $s>0$,
\begin{equation}\label{xf:binomial}
 \frac{(1+\sqrt s)^{2p}}{p+1}
 \le \sum_{i=0}^p\binom p i^2 s^i
 \le (1+\sqrt s)^{2p}
\end{equation}
by comparing the sum of squares of $\binom p i s^{i/2}$ with
the square of their sum, using Cauchy--Schwarz and positivity.
At $s=2$ this puts $F(-1)$ between $\lambda^{2p}/(p+1)$ and
$\lambda^{2p}$.  The Frobenius norm dominates the absolute value
of the entry, so $m/q\to1$ gives
\[
 \liminf\frac{\log C_0}{\nu}
   \ge \frac{\log(4F(-1)^2-1)}{f(e)}-1
   =\frac{4\log\lambda}{c}\sqrt e-1
      +O\left(\frac{\log e}{\sqrt e}\right).
\]
Here $p=e+O(1)$ and we used the expansion of $f$ from
Lemma~\ref{le:entropy}.

For the upper bound, \eqref{eq:cost} applies to either choice of
terminals.  Indeed removing the four weights in~\eqref{eq:weighted}
costs at most $t^{-4qe}$ before restriction, and both denominators
have logarithm $qf(e)+o(q)$.  As in Theorem~\ref{th:budget}, take
$t=1/\lambda-e^{-2/3}$.  Then $B(t)=O(e^{1/3})$ and
$4e\log(1/t)=4e\log\lambda+O(e^{1/3})$, giving the upper bound
$(4\log\lambda/c)\sqrt e-1+O(e^{-1/6})$ on the limsup.
This proves~\eqref{xf:balanced}.

In particular write $g=\sqrt2/192$.  The two-term entropy estimate
gives $f(2e)/f(e)=\sqrt2+g/e+O(e^{-2})$.
For $e=(g/\delta)(1+\sqrt\delta)$ this is less than
$\sqrt2+\delta$ for sufficiently small $\delta>0$.  Both the
liminf and the limsup of $\log C_0/\nu$, multiplied by
$\sqrt\delta$, tend to $4\sqrt g\log\lambda/c$ as
$\delta\downarrow0$.  The dimension limit precedes this last limit.
\end{proof}

\subsection{The one-sided normalization}

\begin{proof}[Proof of Theorem~\ref{th:sharp}\textup{(ii)}]
With $m=q$ and $b_p=\binom{2p}{p}$ the single factor
in~\eqref{xf:single} is now
\[
 G_p(x)=1+(1-x)^{p+1}
 \left[b_p x^{-2p-1}F(x)-(-1)^p x^p F(1/x)\right].
\]
The factor $b_p$ breaks the symmetry of~\eqref{xf:symmetric}.
We center the coefficients of the resulting powers by changing scale.
For $y>0$ put
\begin{align*}
 T_p(y)&=(1+y)^{p+1}y^p F(-1/y)
     =(1+y)^{p+1}\sum_{i=0}^p\binom p i^2 y^{p-i}(1+y)^i,\\
 L_p(y)&=b_p T_p(1/y)+T_p(y)-1 .
\end{align*}
Then $G_p(-y)=-L_p(y)$.  The term $i=p$ in $T_p$ contributes
$(1+y)^{2p+1}$, and $T_p(0)=1$.  Hence $L_p$ has positive
coefficients at every integer power from $-2p-1$ to $2p+1$,
including the constant coefficient $b_p$.

The function $u\mapsto L_p(\exp u)$ tends to infinity at both
ends of the real line and has strictly positive second derivative.
Its derivative at zero is $(1-b_p)T_p'(1)<0$ since $p\ge1$.
Thus the minimizer $t_p$ of $L_p(y)$ on $y>0$ is unique and
$t_p>1$.  Give an integer-valued variable $X$ the law
\[
 \Pr(X=j)=\frac{t_p^j[y^j]L_p(y)}{L_p(t_p)}.
\]
It has mean zero by the minimum condition and variance
$\sigma_p^2>0$.  For a sum $S_q$ of $q$ independent copies,
multiplication of generating functions gives
$[y^j]L_p(y)^q=L_p(t_p)^q t_p^{-j}\Pr(S_q=j)$.
By~\eqref{xf:sum} the second entry on our diagonal is exactly
\begin{equation}\label{xf:alternating}
  (-1)^q L_p(t_p)^q
  \sum_{j\ge1}(-1)^j t_p^{-j}\Pr(S_q=j).
\end{equation}

We check that the alternating signs cost only a polynomial factor.
For fixed $p$ let $\chi(\theta)=\mathbb E\exp(i\theta X)$.
The support contains consecutive integers, so $|\chi(\theta)|<1$
for $0<|\theta|\le\pi$.  Bounded support and centering give
\[
 \chi(\theta)=1-\sigma_p^2\theta^2/2+O_p(|\theta|^3).
\]
Thus for some $\eta>0$ we have
$|\chi(\theta)|\le \exp(-\sigma_p^2\theta^2/4)$ on $|\theta|\le\eta$,
and $|\chi|\le\rho<1$ on $\eta\le|\theta|\le\pi$.
In Fourier inversion
\[
 \Pr(S_q=j)=\frac{1}{2\pi}\int_{-\pi}^{\pi}
       \chi(\theta)^q\exp(-ij\theta)\,d\theta
\]
the latter region contributes at most $\rho^q$ in absolute value.
On the former, put $\theta=v/\sqrt q$.  For fixed $j$ the rescaled
integrand tends to $\exp(-\sigma_p^2v^2/2)$ and is bounded by
$\exp(-\sigma_p^2v^2/4)$ for every $j$.  Consequently
$\sqrt q\,\Pr(S_q=j)$ tends to $1/\sqrt{2\pi\sigma_p^2}$ for fixed
$j$ and is bounded uniformly in $j,q$ at fixed $p$.
Since $\sum_{j\ge1}(-1)^j t_p^{-j}=-1/(1+t_p)$ converges absolutely,
dominated convergence shows that the absolute value of
\eqref{xf:alternating} is asymptotic to
\begin{equation}\label{xf:entry}
   \frac{L_p(t_p)^q}{(1+t_p)\sqrt{2\pi q\sigma_p^2}} .
\end{equation}
For full terminals the logarithm of the denominator in $C_0$ is
$q f(p+1/2)+o(q)$ by Lemma~\ref{le:entropy}.  Restrictions retaining
$U$ preserve the entry and can only decrease that denominator.
Thus in both cases
\[
 \liminf_{q\to\infty}\frac{\log C_0}{q}
 \ge \log L_p(t_p)-f(p+1/2).
\]

It remains to evaluate the exponential scale of the minimum as
$p\to\infty$.  Set
\[
 a(y)=(1+y)(\sqrt y+\sqrt{1+y})^2 .
\]
Applying~\eqref{xf:binomial} with $s=(1+y)/y$ gives
\[
  \frac{1+y}{p+1}a(y)^p\le T_p(y)\le(1+y)a(y)^p .
\]
Also $4^p/(2p+1)\le b_p\le4^p$ by the maximality of the central
binomial coefficient.  At $y_0=16/9$ the two bases agree,
\[
 a(y_0)=4a(1/y_0)=25 .
\]
Evaluating $L_p$ there gives an upper bound for its minimum.
For $y\ge y_0$, $T_p(y)\ge T_p(y_0)$, and for $y\le y_0$,
$b_pT_p(1/y)\ge b_pT_p(1/y_0)$.  The other term is at least one
in either case, so
\[
 \frac{25^p}{(p+1)(2p+1)}
 \le L_p(t_p)\le (2+y_0+1/y_0)25^p .
\]
This proves~\eqref{xf:one} with $K=3$.  All limits in~\eqref{xf:entry}
were taken with $p$ fixed.
\end{proof}

For full terminals, dividing~\eqref{xf:one} by $f(p+1/2)$ gives
\[
 \liminf_{q\to\infty}\frac{\log C_0}{\nu}
 \ge \frac{\log 25}{c}\sqrt p-1
       -O\left(\frac{\log p}{\sqrt p}\right)
 \qquad(p\to\infty).
\]
The order $\sqrt p$ also bounds the limsup from above.  Indeed
the absolute sum of any row of $P$ or $P^{-1}$ indexed by $I$ is
at most $\prod_{(a,i)\in I}2^i\le 2^H$, by expanding the minors
and dropping the requirement of distinct column choices.  Each
operator norm is thus at most $\sqrt{D_q(H)}\,2^H$ by the
Frobenius bound.  By~\eqref{eq:balance}, passing from the balanced
to the one-sided branches multiplies the cost by at most
$D_q(H)2^{2H}$.  Taking logarithms and dividing by $\nu$, this adds
at most $1+2(p+1/2)/f(p+1/2)+o(1)$ as $q\to\infty$.
Now apply~\eqref{xf:balanced} at $e=p+1/2$.  The leading constant
for the one-sided cost remains undetermined by these estimates.
\section{The cost of the one-species construction}\label{se:one}

We now measure the two tensors constructed in the proof of
\cite[Theorem~4.1, pp.~16--19]{OAI} at equal cutoffs $E=H$ and shift $s=0$.
Use Proposition~\ref{pr:split} with $q=1$ in the orthonormal basis
of increasing exterior monomials. Only the $Y$ wire includes the vacuum.
The first tensor $T_+$ comes from the product $Y_I(z)Y_J(w)$ with the
coefficient $[z^{-1}w^0]$ after multiplication by the prescribed power
of $z-w$. Apply the full $C^{-1}$ on the $I$ leg alone, as in
\eqref{eq:balance}, before any restriction of the labels.
This choice matters for the cost. A large coefficient prior to this
change of basis could cancel when the rows are combined. We will find
a diagonal entry that is large after the combination.

\begin{theorem}[One species with the inverse on one leg]\label{th:one}
For the preceding tensors on the full rectangle, put
$d_X=D_1(H)-1$ and $d_Y=D_1(H)$. As $H\to\infty$,
\begin{align}
  \log C_0 &\ge 5H\log\varphi-\log\sqrt{d_Xd_Y}-O(\log H),
       \label{xd:lower}\\
  \log C_0 &\le \bigl(1+3\log\lambda+\log(1+\lambda)\bigr)H
                  +o(\sqrt H). \label{xd:upper}
\end{align}
The same bounds hold with $d_X=d_Y=2^n$ if $H$ is the least cutoff
with $D_1(H)-1\ge 2^n$ and each wire retains its first $2^n$ labels
in order of increasing energy. Ties may be broken arbitrarily, with
the same choice at both ends of a wire. Then $H\sim(n/c)^2$ and
$\log C_0=\Theta(n^2)$.

In both settings the lower bound persists under invertible diagonal
changes of basis paired with their inverses at the opposite wire ends.
\end{theorem}

On the trimmed wires $\log C_0/n$ diverges, even though
$\log R\le \sqrt{2}\,n+o(n)$ by Proposition~\ref{pr:split} and
Lemma~\ref{le:entropy}. The lower bound concerns the particular
operators above. Arbitrary coordinate restrictions can discard the
whole two-particle sector, and general changes of basis can mix the
diagonal entries.

\subsection{A diagonal entry after the change of basis}

Write $p=\lfloor H\rfloor-1\ge 3$, $\ell=p-1$ and $k=p-2$. We use
\begin{equation}\label{xd:labels}
   I=J=\{0,\ell\}, \qquad \alpha=\beta=\{0,k\}.
\end{equation}
The two labels have exactly one mode in common, which causes the terms
with at least one contraction between the two normal products to cancel.
Since $h(I)=p$ is close to the cutoff, just three choices of the
intermediate label contribute to the inverse.

\begin{lemma}\label{xd:entry}
At \eqref{xd:labels} the entry $v$ of $T_+$ is
\begin{align}
 v &=
 \sum_{j=0}^k W_j\left(\frac{p}{j+1}+\varepsilon\right)
 +(1-\varepsilon\ell)d-(1+\varepsilon p)\binom p2, \label{xd:exact}\\
 W_j&=\binom{\ell}{j}\binom{k}{j}\binom{p+j}{p},
 \qquad \varepsilon=(-1)^p,\qquad d=\binom{2p-3}{p-1}. \notag
\end{align}
\end{lemma}

\begin{proof}
The inverse preserves cardinality. Thus we sum over all
$U=\{u_1,u_2\}$ with $u_1<u_2$ and $u_1+u_2\le p$, since
$h(U)=u_1+u_2+1$. With $P$ the matrix of two-row
Pascal minors and $S$ the diagonal row sign of $C$, we have
\[
 (C^{-1})_{IU}=(P^{-\mathsf T}P^{-1}S)_{IU}
     =(-1)^p\sum_K P_{KI}P_{KU}.
\]
Indeed the exponent of the sign is
$2w(K)-w(I)-w(U)+1+w(U)\equiv p\pmod 2$.
By triangularity $K$ must dominate $(0,\ell)$ componentwise, and
$w(K)\le p$. The possibilities $\{0,p\}$, $\{0,\ell\}$, $\{1,\ell\}$
have $P_{KI}=p,1,1$, respectively.

\paragraph{Terms with contractions.}
First fix $U$. In the matching expansion of Proposition~\ref{pr:split}
the fully contracted contribution is $C_{UJ}$, since the coefficient
of $z^{-1}w^0$ in the expansion of $1/(z-w)$ in $w/z$ is one.
Suppose one pair, with derivative orders $i$ in $U$ and $j$ in $J$,
is left unmatched. The remaining multiplier is $(z-w)^{i+j}$.
A creation of mode $b$ in $J$ requires $b\ge j$, so its power
$b-j$ can give total $w$-power zero only for $b=j$ and multiplier
power zero in $w$. On the diagonal the deletion in $U$ then has
the same mode. Normal ordering contributes a minus sign, so this
pair gives
\[
   -\binom{-j-1}{i} N_j
      =-(-1)^i\binom{i+j}{i}N_j,\qquad N_j=c_j a_j.
\]
Here $c_j$ denotes left creation and $a_j$ signed deletion.
A deletion of mode $b$ in $J$ would require $b+j+1\le i+j$,
whereas creation in $U$ requires $b\ge i$.

The scalar in this display is the negative of the scalar for matching
the pair. Listing this pair last gives the sign of the full matching,
since exchanging two pairs is even. Each full matching is obtained
once for each choice of the unmatched $J$ slot. Hence all terms with
at least one contraction sum on our state to
$C_{UJ}(1-N_0-N_\ell)=0$, as $0$ is occupied and $\ell$ is vacant.

\paragraph{The six assignments without contractions.}
Since the particle number is unchanged, two of the four operators
must be deletions. In the normal product they remove $0,k$ before the
two creations restore them. In the order $c_0 c_k a_0 a_k$,
the powers of the undifferentiated modes are
\[
    (b_0,b_1,b_2,b_3)=(0,k,-1,-k-1).
\]
Assign positions $s<t$ to $J$, write $e=b_s$, $f=b_t$, and let
$b,b'$ be the two remaining powers in their original order.
Summing over both orders within $J$ gives the derivative determinant
$\binom f\ell-\binom e\ell$. The required $w$-power from the
multiplier is $a=\ell-e-f$, and homogeneity fixes the $z$-power.

Put $z=1$, $w=x$ and write
\[
 f_i(b)=\sum_{u=0}^i\binom iu\binom bu(1-x)^u .
\]
The multiplier exponent for $U,J$ is $u_1+u_2+p$. Absorb
$(1-x)^{u_1}$ and $(1-x)^{u_2}$ into the two derivative rows of $U$.
For fixed $K$, Cauchy--Binet now gives
\[
 \sum_U P_{KU}(1-x)^{u_1+u_2}
 \begin{vmatrix}
 \binom b{u_1} & \binom{b'}{u_1}\\
 \binom b{u_2} & \binom{b'}{u_2}
 \end{vmatrix}
 =\det\bigl[f_i(b)\quad f_i(b')\bigr]_{i\in K}.
\]
All nonzero minors on the left have $U$ dominated by $K$, so the
energy cutoff omits none. Combining the three choices of $K$ gives
\begin{align*}
 G(b,b')={}&p\bigl(f_p(b')-f_p(b)\bigr)+f_\ell(b')-f_\ell(b)\\
           &+f_1(b)f_\ell(b')-f_1(b')f_\ell(b).
\end{align*}
Moving positions $s,t$ to the end costs $5-s-t$ transpositions,
and $c_0 c_k a_0 a_k$ has diagonal entry $-1$. Including the sign
of the inverse, the contribution of this assignment is therefore
\begin{equation}\label{xd:assignment}
   (-1)^{p+s+t}\left(\binom f\ell-\binom e\ell\right)
     [x^a](1-x)^p G(b,b').
\end{equation}

\paragraph{The leading assignment.}
For $(s,t)=(0,2)$ we have $a=p$ and the signed determinant is $-1$.
We need
$-[x^p](1-x)^pG(k,-k-1)$. Put $F_i=f_i(k)$, and for a polynomial
$F$ of degree at most $i$ write $\mathcal R_i F=x^iF(1/x)$.
Summing first over $i\ge u$ in the definition of $f_i$ gives
\[
   \sum_{i\ge0} f_i(b)z^i=\frac{(1-xz)^b}{(1-z)^{b+1}}.
\]
At $b=-k-1$ this is the same series as at $b=k$ with
$(x,z)$ replaced by $(1/x,xz)$, so $f_i(-k-1)=\mathcal R_i F_i$.
Set $T_i=\varepsilon[x^p](1-x)^pF_i$ and
$S_\ell=-\varepsilon[x^{p-1}](1-x)^p F_\ell$.
Extracting the coefficients of $(1-x)^{p+j}$ in the defining sums
gives
\[
 T_\ell=\sum_{j=0}^k W_j,\qquad
 T_p=\sum_{j=0}^k W_j\frac p{p-j},\qquad
 S_\ell=\sum_{j=0}^k W_j\frac p{j+1}.
\]
Reflection gives
$[x^p](1-x)^p\mathcal R_i F=\varepsilon[x^i](1-x)^p F$.
The last two products in $G(k,-k-1)$ combine to
$\mathcal R_p B-B$ for $B=(-k+\ell x)F_\ell$, since
$f_1(k)=\ell-kx$ and $f_1(-k-1)=-k+\ell x$.
Consequently our contribution is
\[
  S_\ell+\varepsilon T_\ell
    -(1-\varepsilon)\bigl(pT_p-kT_\ell-\ell S_\ell\bigr).
\]
The expression in parentheses vanishes. Indeed, set
$g_j=j^2/(p-j)$ for $0\le j\le k+1$ and $W_{k+1}=0$.
The ratio of consecutive binomial products gives
\begin{align*}
 W_{j+1}g_{j+1}-W_j g_j
 &= W_j\left(\frac{(k-j)(p+j+1)}{j+1}-\frac{j^2}{p-j}\right)\\
 &= W_j\left(k+\frac{\ell p}{j+1}-\frac{p^2}{p-j}\right).
\end{align*}
Summing from $0$ through $k$ gives zero on the left, since
$g_0=0$ and $W_{k+1}=0$ with $g_{k+1}$ finite.
This yields the sum in \eqref{xd:exact}
for both parities of $p$.

\paragraph{The other assignments.}
Let $B_2=\binom p2$. The signed determinant and the coefficient in
\eqref{xd:assignment} are as follows.
\[
\begin{array}{cccc}
 (s,t) & a & \text{signed determinant}
        & [x^a](1-x)^pG(b,b')\\ \hline
 (0,1)&1&0&\text{unused}\\
 (0,3)&2p-2&d&-\varepsilon p-\ell\\
 (1,2)&2&1&-(\varepsilon p+1)B_2\\
 (1,3)&p&-d&-p-\varepsilon\\
 (2,3)&2p-1&d-1&0
\end{array}
\]
For the determinant column use $k<\ell$ and
$\binom{-k-1}{\ell}=(-1)^\ell d$. For the last column the generating
function above gives $f_i(0)=1$, $f_i(-1)=x^i$ and
\[
    [x^j]F_i=(-1)^j\binom{k}{j}\binom{i+k-j}{k}
          \qquad (0\le j\le\min(i,k)).
\]
In row $(0,3)$ the polynomial
$G(k,-1)=2x^p+px^\ell-pF_p-(1+x)F_\ell$
has coefficients $2,p-\varepsilon\ell,-\varepsilon\ell(p+1)$
in descending order from degree $p$.
In row $(1,2)$ we have
\[
 G(0,-k-1)=p\mathcal R_p F_p+2\mathcal R_\ell F_\ell-3-\ell x
\]
with coefficients $-3,(2\varepsilon-1)\ell,\varepsilon(4-p)B_2$
in ascending order from degree zero. In row $(1,3)$,
$G(0,-1)=px^p+2x^\ell-(p+1)-x$.
Finally $G(0,k)$ has degree at most $k$.
Multiplying each by $(1-x)^p$ yields the displayed column.
The sum of the five products is
$(1-\varepsilon\ell)d-(1+\varepsilon p)B_2$, proving \eqref{xd:exact}.
\end{proof}

\subsection{Growth and restriction to equal dimensions}

\begin{proof}[Proof of Theorem~\ref{th:one}]
By Lemma~\ref{xd:entry} it suffices for the lower bound to estimate
the sum in \eqref{xd:exact} and compare it with the two remaining terms.
Every factor $p/(j+1)+\varepsilon$ in that sum lies between
$1/(p-1)$ and $p+1$. Also, replacing $\binom{\ell}{j}$ and
$\binom{k}{j}$ by $\binom pj$ changes their product by at most a
polynomial factor uniformly in $0\le j\le k$. The respective ratios
to $\binom pj$ are $(p-j)/p$ and $(p-j)(p-j-1)/(p(p-1))$.
Hence Stirling's formula, with $a=j/p$, gives
\begin{align*}
 \log W_j &= p\,F(a)+O(\log p),\\
 F(a)&=-3a\log a-2(1-a)\log(1-a)+(1+a)\log(1+a),
\end{align*}
with $0\log 0=0$. The derivative
$\log((1-a)^2(1+a)/a^3)$ changes sign from positive to negative
at $a=1/\varphi$, where $F(a)=5\log\varphi$. Rounding $p/\varphi$
to a nearest integer gives an allowed $j$ for large $p$ and costs
$O(1)$ in the exponent. There are fewer than $p$ terms. Thus the
logarithm of the sum in \eqref{xd:exact} is
$5p\log\varphi+O(\log p)$. The last two terms together have
magnitude at most $2^{2p+O(\log p)}$ by $d\le 2^{2p-3}$.
Since $\varphi>\sqrt{2}$ gives $5\log\varphi>2$,
the diagonal entry $v$ is positive for all sufficiently large $p$ and
\[
       \log v=5p\log\varphi+O(\log p).
\]

At the same position $T_-$ has entry $1-v$, so
\[
    C_0\ge \frac{|v|+|1-v|}{\sqrt{d_Xd_Y}} .
\]
This proves \eqref{xd:lower} since $p=H+O(1)$. Diagonal gauges
multiply either entry by $(a_I/a_J)(b_\alpha/b_\beta)=1$ for
nonzero diagonal factors $a_I,b_\alpha$.

For the upper bound on the full rectangle, use the one-sided
estimate \eqref{eq:oneside} from the weighted bound
\eqref{eq:weighted} of Proposition~\ref{pr:norm}.
At $q=1$ the factor $D_1(H)$ from the two Pascal matrices divided
by $\sqrt{d_Xd_Y}$ tends to one. With $t=\lambda^{-1}-H^{-2/3}$
the exponential factor $2^H t^{-3H}(1+1/t)^H$ has logarithm
\[
    \bigl(1+3\log\lambda+\log(1+\lambda)\bigr)H+O(H^{1/3}).
\]
The remaining logarithmic cost is $O(B(t)+\log H)=O(H^{1/3})$
since the radicand in $B(t)$ has a simple zero at $\lambda^{-1}$.
Using $\|T_-\|_F\le\sqrt{d_Xd_Y}+\|T_+\|_F$ gives \eqref{xd:upper}.

For the prescribed trimming, the minimal cutoff is on the
half-integer grid and
\[
       D_1(H-1/2)\le 2^n < D_1(H).
\]
Lemma~\ref{le:entropy} of Section~\ref{se:entropy} gives
$n=c\sqrt H+o(\sqrt H)$ by applying the estimate at both cutoffs.
Even counting the vacuum, all labels of energy strictly below $H$
fit on either wire. The energies in \eqref{xd:labels} are $p$ and
$p-1$, so the two completed entries survive every permitted tie
choice. This proves the lower bound with denominator $2^n$.
Restriction preserves the identity on the retained labels and cannot
increase either Frobenius norm. Replacing the denominator increases
the upper bound on $\log C_0$ by at most $\log D_1(H)-n=o(n)$.
This gives \eqref{xd:upper} after trimming and proves the asserted
quadratic growth.
\end{proof}

\end{document}